\documentclass[12pt,reqno]{amsart}
\usepackage[letterpaper,left=1in,right=1in,top=1.54in,bottom=1.19in,headsep=14pt]{geometry}
\usepackage{amssymb,amscd}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Proof of a conjectural hypergeometric supercongruence},pdfauthor={Zhi-Wei Sun}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cX}{\mathcal X}
\newcommand{\Xbar}{\overline X}
\newcommand{\cA}{\mathcal A}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Frob}{\operatorname{Frob}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\rig}{\mathrm{rig}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\dd}{\mathrm d}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\gz}{\gamma_p}
\newcommand{\vp}{v_p}
\newcommand{\ve}{\varepsilon}
\newcommand{\vf}{\varphi}
\newcommand{\dlog}{\dd\log}
\newcommand{\ip}{\mathrm i}
\makeatletter
\@namedef{subjclassname@2020}{%
  \textup{2020} Mathematics Subject Classification}
\allowdisplaybreaks[1]
\begin{document}
\hbox{Preprint}
\medskip

\title[Proof of a conjectural supercongruence]{Proof of a conjectural hypergeometric supercongruence}
\author[Zhi-Wei Sun]{Zhi-Wei Sun$^{*}$}
\address{School of Mathematics, Nanjing University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}
\thanks{$^{*}$Supported by the Natural Science Foundation of China (grant no.\ 12371004).}

\begin{abstract}
Let $p\equiv1\pmod3$ be a prime, and let $\Gamma_p$ denote Morita's $p$-adic gamma function. We prove the supercongruence
\[ \sum_{k=0}^{p-1}\frac{(1/4)_k(3/4)_k(1/3)_k(2/3)_k}{k!^4}
 \equiv-\Gamma_p\left(\frac13\right)^9\pmod{p^4},\]
which was conjectured by Long et al. in 2021. Our proof combines a digit decomposition and an analytic reduction modulo a hypergeometric difference operator with the logarithmic Frobenius at the conifold parameter. More generally, if $S_N$ denotes the sum of the first $N$ terms, we prove that $S_{pn}+\Gamma_p(1/3)^9S_{n}\in (pn)^4\mathbb Z_p$ for any positive integer $n$. 
\end{abstract}
\maketitle

\section{Introduction}
Throughout, $\N=\{0,1,2,\ldots\}$, and for $a\in\Q$ and $k\in\N$ we write $(a)_0=1$ and $(a)_k=a(a+1)\cdots(a+k-1)$ if $k>0$. For a prime $p$, $\Qp$ and $\Zp$ denote the field of $p$-adic numbers and its ring of integers, respectively. We normalize $\vp$ by $\vp(p)=1$ and put $|x|_p=p^{-\vp(x)}$, with $\vp(0)=+\infty$. Morita's $p$-adic gamma function $\Gamma_p:\Zp\to\Zp^\times$ is the unique continuous extension of
\begin{equation}\label{morita}
 \Gamma_p(n)=(-1)^n\prod_{\substack{1\le j<n\\p\nmid j}}j
 \qquad(n=1,2,\ldots).
\end{equation}
In particular, $\Gamma_p(0)=1$ (cf.\ \cite{14}). Congruences between $p$-adic numbers are interpreted using $\vp$.

Set
\begin{equation}\label{seq}
 \alpha=\{1/4,3/4,1/3,2/3\},\quad
 a_n=\frac{\prod_{r\in\alpha}(r)_n}{n!^4}
 =\frac{(4n)!(3n)!}{(2n)!(n!)^5\,1728^n},\quad
 S_m=\sum_{0\le n<m}a_n .
\end{equation}
The hypergeometric series $F(z)=\sum_{n\ge0} a_nz^n$ satisfies
\begin{equation}\label{ode}
 LF=0,\qquad L=\theta^4-zH(\theta),\quad H(x)=\prod_{r\in\alpha}(x+r),
 \quad \theta=z\frac{\dd}{\dd z}.
\end{equation}
For $p>3$ all $a_n$ belong to $\Zp$, since the factorial quotient in \eqref{seq} is the product of the multinomial coefficient $(4n)!/(n!)^4$ and the binomial coefficient $\binom{3n}{n}$.

Let $f_0(\tau)=\eta(3\tau)^8$, where $\eta$ is the Dedekind eta function, and denote its $p$th Fourier coefficient by $a_p(f_0)$. The condition $p\equiv1\pmod3$ is precisely the splitting condition in the CM field $\Q(\sqrt{-3})$ for $p>3$. For such primes, Long, Tu, Yui and Zudilin \cite[Theorem~1, Table~1 and Section~7]{13} give
\begin{equation}\label{modthree}
 S_p\equiv a_p(f_0)\equiv\gz:=-\Gamma_p(1/3)^9\pmod{p^3}.
\end{equation}
We shall also use the CM evaluation of the local factor in \cite[Section~7]{13}. The two roots for this weight-four form are the cubes of the two conjugate cubic Jacobi sums. Their product is $p^3$ and their unit root is $\gz$. In particular,
\[
 T^2-a_p(f_0)T+p^3=(T-\gz)(T-p^3/\gz).
\]
In Section~7 of \cite{13}, Long, Tu, Yui and Zudilin conjectured that the modulus in the congruence between $S_p$ and $\gz$ can be increased to $p^4$. We prove this conjecture in a stronger form, valid for arbitrary truncation multipliers and all powers of $p$.

We will obtain the unit-root limit
\begin{equation}\label{limit}
 S_{p^s}\in\Zp^\times\quad(s\ge0),\qquad
 \lim_{s\to\infty}\frac{S_{p^s}}{S_{p^{s-1}}}=\gz
\end{equation}
as a consequence of the following theorem.
\begin{theorem}\label{main}
For every prime $p\equiv1\pmod3$, we have
\begin{equation}\label{first}
 S_p\equiv-\Gamma_p(1/3)^9\pmod{p^4}.
\end{equation}
More generally, for all positive integers $m$ and $s$, we have
\begin{equation}\label{main_multiplier}
 S_{mp^s}+\Gamma_p(1/3)^9S_{mp^{s-1}}\in p^{4s}m^4\Zp.
\end{equation}
In particular,
\[
 S_{p^s}\equiv-\Gamma_p(1/3)^9S_{p^{s-1}}\pmod{p^{4s}}\qquad(s\ge1).
\]
\end{theorem}

Our approach separates the integral estimates from the geometric input. The arithmetic part consists of dividing an analytic block sum by the difference operator $x^4u(x)-H(x)u(x+1)$. Its remainder has degree at most two, and the quotient is divisible by $p^4$. Our main reduction, Theorem~\ref{red}, shows that vanishing of the linear and quadratic coefficients gives the desired congruences with the constant term $\lambda_0$ in place of $\gz$. We then construct a digit-transfer Frobenius matrix and isolate the specialization necessary to make the remainder constant.

For the geometric step, we use a proper semistable toric model with a central fiber consisting of two smooth components meeting in a quadric. A count of the toric boundary strata shows that their smooth proper components have no odd cohomology, so no nontrivial boundary Gysin quotient is required. A comparison using the two-component resolution of the central fiber identifies the filtration on the monodromy quotient. A separate point-count and weight argument identifies its CM representation, which implies the desired Frobenius stability. We determine $\lambda_0$ by comparing a determinant at a smooth fiber and the square of Frobenius on the monodromy quotient. Section~7 illustrates the first-level congruence at $p=7$ by a direct computation.

\section{The analytic block sum}
In what follows assume $p\equiv1\pmod3$, so $p\ge7$. Write $\Zp\langle x\rangle$ for the algebra of restricted series $\sum_{j\ge0}u_jx^j$ with $u_j\in\Zp$ and $u_j\to0$. Congruences of power series below are coefficientwise. Put
\[
 q=1728^{1-p},\quad h_j=\sum_{i=1}^{p-1}i^{-j},\quad
 P_j(x)=\sum_{i=0}^{x-1}i^j\quad(x\in\N),
\]
where the last expression is interpreted as its polynomial extension to $\Q[x]$. Set $\Delta P_j(x)=P_j(4x)+P_j(3x)-P_j(2x)-5P_j(x)$ and define
\begin{gather}
 \Phi(x)=\exp\left(x\log q+\sum_{j=1}^\infty
 \frac{(-1)^{j+1}p^jh_j}{j}\Delta P_j(x)\right),\label{phi}\\
 \Phi_k(x)=\Phi(x)\frac{\prod_{r\in\alpha}(r+px)_k}{(1+px)_k^4}
 \quad(0\le k<p),\qquad B(x)=\sum_{k=0}^{p-1}\Phi_k(x).\label{phik}
\end{gather}
\begin{lemma}\label{analytic}
The functions in \eqref{phi} and \eqref{phik} are analytic on $|x|_p\le p^{3/5}$ and have Gauss norm at most one there. For all $b\in\N$ and $0\le k<p$,
\begin{equation}\label{digit}
 a_{pb+k}=a_b\Phi_k(b).
\end{equation}
Moreover, on putting $\ell=p^{-1}\log q$ and $h=p^{-1}h_2$, we have
\begin{equation}\label{phiex}
 \log\Phi(x)\equiv p\ell x-13p^3hx^3\pmod{p^4}.
\end{equation}
\end{lemma}
\begin{proof}
The Stirling numbers $S(j,r)$ of the second kind are defined by
\[
 x^j=\sum_{r=0}^j S(j,r)x(x-1)\cdots(x-r+1),
\]
where the empty product is one. For $j\ge1$,
\[
 P_j(x)=\sum_{r=0}^j\frac{S(j,r)}{r+1}x(x-1)\cdots(x-r).
\]
Thus its coefficients have valuations at least $-\lfloor\log_p(j+1)\rfloor$. By summing powers over $\Fp^\times$, $h_1,h_2,h_3\in p\Zp$. Replacing $i$ by $p-i$ in $h_1$ gives
\begin{equation}\label{h1}
 2h_1\equiv-ph_2-p^2h_3\equiv-ph_2\pmod{p^3}.
\end{equation}
In particular $h_1\in p^2\Zp$. On the closed disc of radius $p^{3/5}$, the $j$th summand in the logarithm in \eqref{phi} has Gauss-norm valuation at least
\[
 j+\vp(h_j)-\vp(j)-\lfloor\log_p(j+1)\rfloor-\frac{3(j+1)}5.
\]
For $j=1,2,3$ use the preceding bounds on $h_j$. For $4\le j\le12$, direct inspection using $p\ge7$ gives a lower bound of $1/5$. For $j\ge13$, use $\vp(j)\le(j-1)/(p-1)$ and $\lfloor\log_p(j+1)\rfloor\le j/(p-1)$. The lower bound is at least $j/15-13/30$, which tends to infinity and exceeds $1/5$. The term $x\log q$ has valuation at least $2/5$. Since $1/5>1/(p-1)$, the exponential converges in the algebra of the closed disc. The rational factors in \eqref{phik} have norm at most one there and their denominators have norm-one inverses.

For $m\ge0$, separating multiples of $p$ in $(pm)!$ gives
\[
 (pm)!=p^m m!\prod_{i=0}^{m-1}\prod_{j=1}^{p-1}(pi+j).
\]
In \eqref{seq}, the factors $p^m$ and the powers of $(p-1)!$ cancel since $4+3-2-5=0$. Taking logarithms of the remaining products of $1+pi/j$ yields $a_{pb}/a_b=\Phi(b)$, where the factor $q^b$ accounts for $1728^{-pb}/1728^{-b}$. The ratio of the next $k$ successive terms proves \eqref{digit}.

For $j\ge4$ we have $j-\vp(j)-\lfloor\log_p(j+1)\rfloor\ge4$. The $j=3$ term also vanishes modulo $p^4$, since $h_3\in p\Zp$. Direct calculation gives $\Delta P_1(x)=8x^2$ and $\Delta P_2(x)=26x^3-8x^2$. Inserting these identities in \eqref{phi} and using \eqref{h1} proves \eqref{phiex}.
\end{proof}

Write $B(x)=\sum_{j\ge0}c_jx^j$. Lemma~\ref{analytic} gives $\vp(c_j)\ge\lceil3j/5\rceil$.
\begin{lemma}\label{tail}
We have $c_j\in p^4\Zp$ for every $j\ge3$.
\end{lemma}
\begin{proof}
The assertion for $j\ge4$ follows from \eqref{phiex}, because the coefficient of degree $j$ in the rational factor in \eqref{phik} is divisible by $p^j$, and the coefficient of degree $i$ in $\exp(p\ell x-13p^3hx^3)$ is in $p^4\Zp$ for $i\ge4$ (use $\vp(m!)\le m/(p-1)$ and inspect $4\le i<p$). To deal with $j=3$, we work temporarily over $\Fp$. Put
\[
 R_k(X)=\frac{\prod_{r\in\alpha}(X+r)_k}{(1+X)_k^4},\quad
 T(X)=\sum_{k=0}^{p-1}R_k(X),\quad
 V(X)=\prod_{r\in\alpha}\prod_{i=0}^{[-r]_p}(X-i),
\]
where $[u]_p$ denotes the least nonnegative residue of $u\in\Zp$ modulo $p$. Since $R_p(X)=1$ in $\Fp(X)$, we have
\[
 H(X)T(X+1)=(X+1)^4T(X)\ \ \text{and}\ \ 
 H(X)V(X+1)=(X+1)^4V(X).
\]
The rational function $T/V$ is invariant under $X\mapsto X+1$. Its only possible finite poles are in $\Fp$. At $X=0$ its pole order is at most four, and consequently the same is true at each element of $\Fp$.

We claim that $T(X)=O(X^{-(p-1)})$ at infinity. For $0\le j\le p-2$ the coefficient of $X^{-j}$ in $R_k(X)$ is a polynomial in $k$ of degree at most $j$ over $\Fp$. Indeed the coefficient of $X^{-i}$ in the formal logarithm of $R_k$, truncated through degree $p-2$ in $X^{-1}$, is
\[
 \frac{(-1)^{i+1}}{i}\sum_{s=0}^{k-1}
 \left(\sum_{r\in\alpha}(s+r)^i-4(s+1)^i\right).
\]
The summand has degree at most $i-1$ in $s$ and its sum is a polynomial of degree at most $i$ in $k$ for $1\le i\le p-2$. Exponentiation proves the asserted degree bound. Summation over $k\in\Fp$ now proves the claim. Since $\deg V=2p+2$, the translation-invariant polynomial $(X^p-X)^4T/V$ has degree at most $p-1$. Any such polynomial is constant, by comparing the leading term of its difference. Hence for some $C\in\Fp$,
\[
 T(X)=\frac{CV(X)}{(X^p-X)^4}.
\]
Expanding at zero gives
\begin{equation}\label{expand}
 T(X)\equiv T(0)\prod_{r\in\alpha}\prod_{i=1}^{[-r]_p}(1-X/i)\pmod{X^4}.
\end{equation}

For $0\le m<p$, put $H_m^{(j)}=\sum_{i=1}^m i^{-j}$. We shall use
\begin{equation}\label{harm}
 \sum_{r\in\alpha}H_{[-r]_p}^{(1)}\equiv\ell\pmod p,\ \ 
 \sum_{r\in\alpha}H_{[-r]_p}^{(2)}\equiv0\pmod p,\ \ 
 \sum_{r\in\alpha}H_{[-r]_p}^{(3)}\equiv-39h\pmod p.
\end{equation}
For $d=2,3,4$ and $1\le i<p$, write $di=pb_i+t_i$ with $1\le t_i<p$. The $t_i$ permute $1,\ldots,p-1$, and for $m=1,2,3$,
\[
 \sum_{j=1}^{d-1}H_{\lfloor jp/d\rfloor}^{(m)}
 =\sum_{i=1}^{p-1}(d-1-b_i)i^{-m}
 \equiv-\sum_{i=1}^{p-1}b_i i^{-m}\pmod p.
\]
Multiplying $t_i=di-pb_i$ modulo $p^2$ gives $\sum_i b_i/i\equiv d(d^{p-1}-1)/p\pmod p$. Summing $t_i^{-2}$ modulo $p^2$ yields
\[
 h_2\equiv d^{-2}h_2+2pd^{-3}\sum_i b_i/i^3\pmod{p^2}.
\]
Thus $\sum_i b_i/i^3\equiv d(d^2-1)h/2\pmod p$. For $m=2$, the paired indices $\lfloor jp/d\rfloor$ and $\lfloor(d-j)p/d\rfloor$ give zero modulo $p$. The multiset $\{[-r]_p:r\in\alpha\}$ is the union of the indices for $d=3$ and $d=4$, with the index for $d=2$ deleted. If $Q_p(d)=(d^{p-1}-1)/p$, then
\[
 -3Q_p(3)-4Q_p(4)+2Q_p(2)\equiv-3Q_p(3)-6Q_p(2)\equiv\ell\pmod p.
\]
The cubic sum modulo $p$ equals $-(24+60-6)h/2=-39h$. This proves \eqref{harm}.

To compute $c_3/p^3$ modulo $p$, first truncate \eqref{phik} through degree three and set $x=X/p$ over $\Qp$. By \eqref{phiex} the resulting coefficients are integral. In $\Fp[X]/(X^4)$, \eqref{expand}--\eqref{harm} give
\begin{align*}
 \exp(\ell X-13hX^3)T(X)
 &=T(0)\exp\left(\ell X-13hX^3-\sum_{j=1}^3\frac{X^j}{j}
 \sum_{r\in\alpha} H_{[-r]_p}^{(j)}\right)=T(0).
\end{align*}
Here the exponential expressions are truncated to degree at most three. It follows that $c_3/p^3\equiv0\pmod p$.
\end{proof}

\section{A difference-operator reduction}
Define
\begin{equation}\label{difference}
 (K_zu)(x)=x^4u(x)-zH(x)u(x+1).
\end{equation}
\begin{lemma}\label{division}
There exist $\lambda_0,\lambda_1,\lambda_2\in\Zp$ and $u\in p^4\Zp\langle x\rangle$, obtained by convergent termwise polynomial division, such that
\begin{equation}\label{rem}
 B(x)=\lambda_0+\lambda_1 x+\lambda_2x^2+K_1u(x).
\end{equation}
\end{lemma}
\begin{proof}
Since $\sum_{r\in\alpha} r=2$, the highest term of $K_1 x^i$ is $-(i+2)x^{i+3}$. Successive cancellation thus gives unique polynomials $u_j,r_j$ with $\deg r_j\le2$ and $x^j=r_j+K_1u_j$. If $j\le2$ then $u_j=0$. If $j\ge3$, the coefficients of both polynomials have valuations at least $-\vp((j-1)!)$, since at each step one divides by an integer from $2$ to $j-1$, each used at most once.

For $3\le j\le p$, Lemma~\ref{tail} gives $c_j\in p^4\Zp$ and $\vp((j-1)!)=0$. The only case with $j=p+1<9$ is $p=7$, $j=8$, when $\vp(c_8)\ge5$ and $\vp(7!)=1$. For $j\ge\max(9,p+1)$,
\[
 \vp(c_j)-\vp((j-1)!)\ge\frac{3j}{5}-\frac{j-1}{p-1}
 \ge\frac{13j+5}{30}>4,
\]
and the right-hand side tends to infinity. Consequently $\sum_j c_j u_j$ converges in $p^4\Zp\langle x\rangle$ and $\sum_j c_j r_j$ converges to a polynomial of degree at most two with integral coefficients. The operator $K_1$ is continuous on $\Zp\langle x\rangle$. Taking limits proves \eqref{rem}.
\end{proof}

\begin{theorem}\label{red}
If the remainder in \eqref{rem} is constant, then for every positive integer $m$ we have $S_{pm}-\lambda_0 S_m\in p^4m^4\Zp$. In particular,
\begin{equation}\label{power}
 S_{p^s}\equiv\lambda_0 S_{p^{s-1}}\pmod{p^{4s}}\qquad(s=1,2,\ldots),
\end{equation}
and $\lambda_0$ is a unit satisfying $\lambda_0\equiv\gz\pmod p$.
\end{theorem}
\begin{proof}
By \eqref{digit}, for every $m\ge1$,
\[
 S_{pm}=\sum_{b=0}^{m-1} a_b B(b).
\]
The recurrence $H(b)a_b=(b+1)^4 a_{b+1}$ gives the exact telescoping identity
\[
 \sum_{b=0}^{m-1}a_b(K_1u)(b)=-m^4a_m u(m).
\]
If $\lambda_1=\lambda_2=0$, this yields $S_{pm}-\lambda_0 S_m=-m^4a_m u(m)\in p^4m^4\Zp$ by Lemma~\ref{division}. Taking $m=p^{s-1}$ gives \eqref{power}. Since $S_1=1$, the case $s=1$ and \eqref{modthree} give $\lambda_0\equiv S_p\equiv\gz\not\equiv0\pmod p$.
\end{proof}

\section{Digit transfer and a local Frobenius criterion}
Let $E_p$ be the completion of $\Qp(z)$ for its $p$-adic Gauss norm. The functions in \eqref{phik} have coefficient valuations growing at least linearly with the degree. For a polynomial $f$ in $x$ put
\begin{equation}\label{transfer}
 (T_zf)(x)=\sum_{k=0}^{p-1}z^k\Phi_k(x)f(px+k).
\end{equation}
This notation is unrelated to the rational function $T(X)$ in the proof of Lemma~\ref{tail}. Extend $T_z$ linearly over rational functions of $z$.
\begin{lemma}\label{mat}
For polynomials $f$ in $x$ we have
\begin{align}
 T_zK_zf&=p^4K_{z^p}\big(\Phi(x)f(px)\big),\label{commute}\\
 (\theta+px)T_z f&=T_z(\theta+x)f.\label{conn}
\end{align}
Let $M(z)=(m_{ij}(z))_{0\le i,j\le3}$ be obtained by reducing each $T_z x^i$ modulo $K_{z^p}$ to its remainder $\sum_{j=0}^3 m_{ij}(z)x^j$ by termwise polynomial division. The entries of $M$ belong to $E_p$ and
\begin{equation}\label{matrix}
 \theta M=A(z)M-pM A(z^p),
\end{equation}
where $A$ is the companion matrix defined by $\theta Y=A(z)Y$ for $Y=(y,\theta y,\theta^2y,\theta^3y)^t$, $Ly=0$. Moreover $M$ is invertible over $E_p$.
\end{lemma}
\begin{proof}
The identities
\[
 (px+k)^4\Phi_k(x)=H(px+k-1)\Phi_{k-1}(x)\qquad(1\le k<p),
\]
and
\[
 H(px+p-1)\Phi_{p-1}(x)=p^4 H(x)\Phi(x+1)
\]
follow from \eqref{digit} and the recurrence for $a_n$ on nonnegative integers $x$, hence as analytic identities. Substitution in \eqref{transfer} makes the intermediate terms telescope, proving \eqref{commute}. Differentiating $z^k$ proves \eqref{conn}.

For $w\ne1$, polynomial division by $K_w$ uses the leading coefficient $1-w$. For a monomial of degree $j$, its remainder and quotient have coefficients bounded in norm by $\max(1,|1-w|_p^{-j})$ when $|w|_p\le1$. Thus for $w=z^p$ the reductions of \eqref{transfer} converge on $|z|_p\le1$, $|1-z^p|_p>p^{-1/2}$, and in $E_p$, since $|1-z^p|_{E_p}=1$. The coefficient estimates also permit differentiation in $z$ on smaller closed subdomains. The identity
\[
 (\theta+px)K_{z^p}g=K_{z^p}(\theta+px)g
\]
and its analogue for $\theta+x$ and $K_z$ show that these connections descend to the reduced spaces. Termwise reduction is legitimate in these identities. Division, translation by one, multiplication by $x$, and differentiation preserve convergence for the exponentially decreasing coefficients on sufficiently small closed subdomains of the indicated domain. The matrix of the source connection applied to the column of basis elements $1,x,x^2,x^3$ is exactly $A(z)$. Consequently \eqref{matrix} follows from \eqref{commute}--\eqref{conn}.

Choose $R\in|\overline{\Q}_p^\times|_p$ with $R<1$ and $R^p>p^{-1/2}$. Put
\[
 W_R=\{|z|_p<R^{-1},\ |1-z|_p>R\},\qquad
 V_R=W_R\cap\{|z|_p>R\}.
\]
The same divisions give analytic functions on $W_R$. Indeed, for $|z|_p\le1$ in this domain, the binomial expansion gives $|1-z^p|_p=|1-z|_p^p>p^{-1/2}$. For $|z|_p>1$, put $w=z^p$. Every coefficient of $K_w x^i$ has norm at most $|w|_p=|1-w|_p$. Cancelling the leading term therefore does not increase the maximum coefficient norm, and the quotient coefficients satisfy the same bound as the input. For $0\le i\le3$ the coefficient of $x^j$ in $T_z x^i$ has norm at most $C_R p^{-3j/5}$ by Lemma~\ref{analytic}, since the powers $z^k$ in \eqref{transfer} are bounded. These bounds give locally uniform convergence on $W_R$ and \eqref{matrix} there.

At $z=0$, reduction is by $x^4$, and $T_0x^i=\Phi(x)(px)^i$. Since $\Phi(0)=1$, $M(0)$ is upper triangular with diagonal entries $1,p,p^2,p^3$. By \eqref{matrix} and the determinant differentiation formula, $\delta=\det M$ satisfies
\[
 \theta\delta=\left(\frac{2z}{1-z}-\frac{2pz^p}{1-z^p}\right)\delta,
 \qquad \delta(0)=p^6,
\]
where $\tr A(z)=2z/(1-z)$ follows from $\sum_{r\in\alpha}r=2$. The unique power series solution at zero gives
\begin{equation}\label{det}
 \det M(z)=p^6\left(\frac{1-z^p}{1-z}\right)^2 .
\end{equation}
The identity principle extends \eqref{det} to the connected domain $W_R$. The right-hand side is nowhere zero there. Evaluation at the Gauss point gives invertibility over $E_p$, and $M$ and $M^{-1}$ are analytic on $V_R$.
\end{proof}

\begin{lemma}\label{local}
The space of formal power series solutions of $Ly=0$ at $z=1$ has dimension three. The map $y\mapsto(y(1),\theta y(1),\theta^2y(1))$ is an isomorphism from this space to $\Qp^3$.
\end{lemma}
\begin{proof}
Put $t=z-1$. In $L$ the coefficient of $\dd^4/\dd t^4$ is $-t(1+t)^4$ and the coefficient of $\dd^3/\dd t^3$ at $t=0$ is $-2$. For $y=\sum_{n\ge0}b_nt^n$, comparison of coefficients of $t^m$ in $Ly$ yields the coefficient $-(m+3)(m+2)^2(m+1)$ of $b_{m+3}$, with all other terms involving $b_0,\ldots,b_{m+2}$. Thus $b_0,b_1,b_2$ may be prescribed arbitrarily and determine the solution uniquely. These are equivalent to the asserted triple of derivatives.
\end{proof}

\begin{proposition}\label{crit}
Suppose all formal power series solutions of $Ly=0$ at $z=1$ converge on $|z-1|_p<1$. Write
\[
 B(x,z)=\sum_{k=0}^{p-1} z^k\Phi_k(x)=\sum_{j\ge0}c_j(z)x^j\ \ \text{and}\ \ 
 G_y(z)=\sum_{j\ge0}c_j(z)(\theta^jy)(z^p)
\]
for such a solution $y$. If $G_y(1)=\lambda y(1)$ for every such $y$, for a common scalar $\lambda\in\Qp$, then $\lambda_1=\lambda_2=0$, $\lambda_0=\lambda$, and \eqref{power} holds.
\end{proposition}
\begin{proof}
For $p^{-1/2}<r<1$, on $|z-1|_p\le r$ the norm of $\theta$ acting on analytic functions is at most $r^{-1}$. Also $|z^p-1|_p\le r$. Thus the defining series for $G_y$ converges uniformly there by Lemma~\ref{analytic}. For any polynomial $f$ the identity
\[
 f(\theta)L=\theta^4f(\theta)-zH(\theta)f(\theta+1)
\]
implies that $((K_1f)(\theta)y)(1)=0$. To pass from polynomials to \eqref{rem}, note from the proof of Lemma~\ref{division} that for $j\ge p+1$ the coefficients of $c_j u_j$ and $c_j r_j$ have valuations at least $j/2-(j-1)/(p-1)$, and their degrees are at most $j$. Hence their termwise differential evaluations at $1$ converge for $r$ sufficiently close to one. It follows that
\[
 G_y(1)=\lambda_0 y(1)+\lambda_1\theta y(1)+\lambda_2\theta^2y(1).
\]
By Lemma~\ref{local} the three initial values are independent. Comparison with the hypothesis gives $\lambda_0=\lambda$ and $\lambda_1=\lambda_2=0$. Theorem~\ref{red} now applies.
\end{proof}

\section{A criterion in terms of logarithmic Frobenius}
Let $\cD$ denote the differential module of \eqref{ode}, with cyclic vector $\omega$ satisfying $L\omega=0$. Consider the canonical logarithmic extension at $z=1$ after the change of variable $z=1+s^2$, with nilpotent residue $N$. Its limiting fiber is denoted by $D$, and we use $\omega(1)$ for the value at $s=0$ of the extended cyclic section. The indicial polynomial at $z=1$ is $\rho(\rho-1)^2(\rho-2)$. In characteristic zero the Frobenius method gives solutions expressed in nonnegative powers of $z-1$ and polynomials in $\log(z-1)$. The monodromy is unipotent, and its fixed solutions are precisely the log-free solutions, which have no negative powers. By Lemma~\ref{local} this fixed space has dimension three, so the monodromy has one Jordan block of size two and two of size one. The quadratic base change multiplies its logarithm by two and does not change its rank. In particular $N^2=0$ and $\operatorname{rank}N=1$.

These calculations can be made over $\CC$ and transferred to the characteristic-zero formal logarithmic extension. In a logarithmic frame with nilpotent residue the connection is formally equivalent, by an invertible power-series matrix, to its constant-residue connection: the recursion for this matrix uses the invertible operators $nI+\operatorname{ad}N$ for $n>0$. The log-free coefficient matrix of a fundamental system of periods is therefore invertible over formal power series in that frame. Since all the periods of $\omega$ have no negative powers, the coordinates of $\omega$ in this frame have no poles. The extension and this conclusion are defined over the parameter field: two lattices with logarithmic connections and nilpotent residues that are isomorphic on the punctured formal disc have a unique horizontal extension of that isomorphism. Indeed, the leading negative Laurent coefficient of a horizontal matrix would be killed by an invertible operator $nI+N_2(\cdot)-(\cdot)N_1$ with $n<0$, where $N_1,N_2$ are the residues; the same applies to the inverse. This proves the assertion by descent from characteristic zero, without a comparison with Frobenius.

The regular horizontal covectors correspond, by their initial values, to $(D/\im N)^\vee$. In the original coordinate they give exactly the formal power-series scalar solutions. After quadratic base change they are the pullbacks of those solutions, since the canonical logarithmic extension pulls back to the nilpotent-residue extension and the fixed subspace is unchanged. Evaluation against the covectors is evaluation of the solutions at $z=1$. By Lemma~\ref{local} some such value is nonzero. Hence the class of $\omega(1)$ in $D/\im N$ is nonzero.

\begin{proposition}\label{logcrit}
Suppose the following two properties hold.
\begin{itemize}
\item[(i)] The logarithmic bundle on the $s$-disc carries an invertible horizontal Frobenius $\vf_a$ for $a(s)=s^p$, including at zero. On an inner annulus $\rho\le|s|_p<1$, for some $\rho<1$, its inverse changed to the lift inducing $z\mapsto z^p$ has matrix $c^{-1}M(1+s^2)$ in the pulled-back cyclic bases, for a constant $c\in\Qp^\times$. The change is given by a convergent horizontal Taylor isomorphism.
\item[(ii)] The class of $\omega(1)$ in $D/\im N$ spans a Frobenius-stable line.
\end{itemize}
Let $\beta$ be the eigenvalue of $\vf_a(0)$ on the line in (ii). Then $\lambda_1=\lambda_2=0$, $\lambda_0=c/\beta$, and \eqref{power} holds.
\end{proposition}
\begin{proof}
Write $\cD_{\log}$ for the logarithmic bundle on the $s$-disc, and write $\vf_a:a^*\cD_{\log}\to\cD_{\log}$ for its geometric Frobenius, where $a(s)=s^p$. (The coefficient Frobenius on $\Qp$ is the identity.) A horizontal formal covector $\ell$ which annihilates the image of the residue at zero has positive radius of convergence. In a logarithmic frame the coefficients are obtained successively by inversion of matrices $nI\pm N^t$ for $n>0$. As $N^2=0$, the inverses have norms bounded by a fixed constant times $|n|_p^{-2}$. The coefficients of the positive-degree part of the connection matrix have norms bounded by $C^j$ in degree $j$ for some $C\ge1$ (increase $C$ to absorb a fixed factor). By induction on $n$, the coefficients of the covector are bounded by $C_1^n|n!|_p^{-2}$ times the norm of its initial value, for a sufficiently large $C_1$. Indeed each term of the recursion is bounded using $(n-j)!\mid(n-1)!$ for $1\le j\le n$. Legendre's bound on $\vp(n!)$ then gives positive radius. The operator
\begin{equation}\label{covector}
 \ell\longmapsto\ell(a(s))\circ\vf_a(s)^{-1}
\end{equation}
acts bijectively on the space of horizontal formal covectors regular at zero. On their initial values it acts by precomposition with the invertible map $\vf_a(0)^{-1}$, which preserves $\im N$ because $N\vf_a(0)=p\vf_a(0)N$. Choose a common positive radius $r_0<1$ for a basis of this space. Every member is the image under \eqref{covector} of another member, and the Frobenius and its inverse are analytic on the disc. Thus every member extends successively to discs of radii $r_0^{1/p},r_0^{1/p^2},\ldots$. Uniqueness of the formal series makes these extensions compatible. In particular all the holomorphic scalar solutions $y$ converge on $|z-1|_p<1$, since their pullbacks $y(1+s^2)=\ell(s)(\omega(1+s^2))$ are even power series in $s$.

For $y$ as above the first component of
\[
 M(z)\big(y(z^p),(\theta y)(z^p),(\theta^2y)(z^p),(\theta^3y)(z^p)\big)^t
\]
equals $G_y(z)$ for $|z-1|_p$ sufficiently close to one from below. To justify this evaluation, the identity $f(\theta)L=\theta^4 f(\theta)-zH(\theta)f(\theta+1)$ annihilates $y$ for each polynomial quotient in the division of Lemma~\ref{mat}, at $w=z^p$. On each closed subannulus where $|1-w|_p\ge d>p^{-1/2}$, the norm of each divided polynomial is at most $d^{-j}$ for an input monomial $x^j$, and the coefficient of $x^j$ in the input block is at most $p^{-3j/5}$. Differential evaluation of those polynomials on $y$ is bounded by an additional factor $r^{-j}$ times the norm of $y$ on $|w-1|_p\le r$, where $r<1$ can be chosen as close to one as necessary and larger than the outer radius of the subannulus in the $w$ variable. Choose $r$ with $p^{3/5}dr>1$. This proves convergence of the evaluated divisions and the asserted equality.

Set $b(s)=s^pu(s)$, where
\[
 u(s)=\left(\frac{(1+s^2)^p-1}{s^{2p}}\right)^{1/2} \ \ \text{with}\ \ 
 |u(s)-1|_p<1.
\]
Here $u$ exists on $\rho\le|s|_p\le1$ for $\rho<1$ sufficiently close to one. Then $1+b(s)^2=(1+s^2)^p$. By (i), on the common inner annulus there is a horizontal Taylor isomorphism $\ve_{a,b}:a^*\cD_{\log}\to b^*\cD_{\log}$ for which
\[
 \vf_b^{-1}=\ve_{a,b}\circ\vf_a^{-1},
\]
where $\vf_b$ is the geometric Frobenius for the changed lift. Increasing $\rho$ if necessary, the convergent divisions in Lemma~\ref{mat} are valid on the annulus in (i). For any horizontal covector $\ell$ on the open disc, $\ell(b(s))\circ\ve_{a,b}=\ell(a(s))$. Indeed on the exactified log diagonal the Taylor isomorphism is horizontal and is the identity on the diagonal. Its restriction to the disc with coordinates $(a,u)$, with $|a|_p<1$ and $|u-1|_p<1$, identifies the two pullbacks of a horizontal covector by uniqueness of the Taylor series in $u-1$. The equality then holds on that disc by convergence. Thus for $\rho\le |s|_p<1$,
\begin{align*}
 G_y(1+s^2)&=c\,\ell(b(s))\big(\vf_b^{-1}(\omega(1+s^2))\big)=c\,\ell(a(s))\big(\vf_a^{-1}(\omega(1+s^2))\big).
\end{align*}
The last expression is analytic on the entire open disc, including at zero. So is the first by the uniform convergence argument of Proposition~\ref{crit}. The rigid analytic identity principle extends the equality to $s=0$. By (ii), $\vf_a(0)^{-1}$ acts on the class of $\omega(1)$ in $D/\im N$ by multiplication by $\beta^{-1}$. Every $\ell(0)$ in question annihilates $\im N$. Consequently $G_y(1)=c\beta^{-1} y(1)$ for every holomorphic solution. Proposition~\ref{crit} gives the assertion.
\end{proof}

\begin{remark}
Suppose $D$ carries the limiting Hodge filtration of a weight-three realization and its monodromy quotient $\ker N/\im N$ is identified as a filtered Frobenius module with the crystalline realization of the rank-two CM motive of $\eta(3\tau)^8$. If $\omega(1)\in\ker N$ maps to its highest Hodge line, property (ii) follows. Indeed at a split prime the CM representation is the direct sum of two crystalline characters of distinct Hodge weights $0$ and $3$. The highest Hodge line of their filtered direct sum is Frobenius-stable. This argument requires a filtered identification in addition to the identification of Frobenius characteristic polynomials.
\end{remark}

\section{The geometric model and the filtered comparison}
The canonical circuit for \eqref{seq} is
\[
 \gamma=(-4,-3,1,1,1,1,1,2).
\]
We use the associated five-dimensional affine variety in the presentation of Beukers, Cohen and Mellit \cite[(1.1)]{3}:
\begin{equation}\label{affine}
 X_z:\quad\sum_{i=1}^8 x_i=0,\qquad
 -1728\frac{x_3x_4x_5x_6x_7x_8^2}{x_1^4x_2^3}=z,
\end{equation}
in the projective torus. The cyclotomic parameters are recovered from
\[
 \frac{(T^4-1)(T^3-1)}{(T^2-1)(T-1)^5}
 =\frac{(T^2+1)(T^2+T+1)}{(T-1)^4}.
\]
We will determine the rank, Hodge level and special arithmetic realization of the cohomology used below. For the arithmetic identifications we use the affine point-count formula of Beukers, Cohen and Mellit, which applies also at the singular parameter.

There is a unique singular point of the affine $X_1$. In fact the critical point equations give $x_i=c\gamma_i$ for a common nonzero scalar $c$, and substitution in \eqref{affine} gives $z=1$. At this point the Hessian, up to a unit scalar, is induced by $\sum_i\gamma_i u_i^2$ on
\[
 \bigg\{(u_i):\sum_i\gamma_i u_i=0\bigg\}\big/\langle(1,\ldots,1)\rangle.
\]
Since all $\gamma_i$ are units in characteristic $p>3$, the bilinear form on the full space is nondegenerate, and the displayed quotient is nondegenerate. Thus the singular point is an ordinary double point, including in characteristic $p>3$.

A useful three-dimensional presentation can be obtained as follows. Put $u_i=-x_{i+2}/x_1$ for $1\le i\le4$, $v_1=-x_7/x_2$, $v_2=-x_8/x_2$, and $r=x_2/x_1$. Then \eqref{affine} becomes
\[
 A+rB=0,\qquad 1728u_1u_2u_3u_4v_1v_2^2=z,
\]
where $A=1-u_1-u_2-u_3-u_4$ and $B=1-v_1-v_2$. Let $B_z$ be the five-dimensional torus given by the monomial equation and let $Z_z\subset B_z$ be the complete intersection $A=B=0$. Eliminating $v_1$ identifies the coordinate ring of $B_z$ with the Laurent polynomial ring in $u_1,\ldots,u_4,v_2$. Over an algebraic closure of any field of characteristic different from two and three, $A$ is irreducible in this ring and does not divide $B=1-v_2-z/(1728u_1u_2u_3u_4v_2^2)$, since the latter has a nonzero coefficient of $v_2$ even modulo $A$. The equation $A+rB=0$ is primitive and linear in $r$ over this unique factorization ring and is irreducible, also after inverting $r$. This proves that $X_z$ is geometrically irreducible for every $z\ne0$, including $z=1$. The closure of $X_z$ in $B_z\times\PP^1$ is the blow-up of $B_z$ along $Z_z$, for $z\ne0,1$. Indeed the graph of $r=-A/B$ is the blow-up of the ideal $(A,B)$, and the two equations define a smooth center of codimension two when $z\ne0,1$. Both hypersurfaces are smooth, and proportionality of $\dd A,\dd B$ at a common zero would give a nonzero $r$ for which $A+rB=0$ is singular. The loci $r=0$ and $r=\infty$ of this blow-up are disjoint and are respectively isomorphic to the smooth hypersurfaces $A=0$ and $B=0$ of $B_z$.

The period in \eqref{ode} is also visible in this presentation. Let
\[
 \xi=\dlog u_1\wedge\dlog u_2\wedge\dlog u_3\wedge\dlog u_4\wedge\dlog v_2 .
\]
Substitute $v_1=z/(1728u_1u_2u_3u_4v_2^2)$. On a product of small circles $|u_i|=|v_2|=\ve$, for $|z|$ sufficiently small, the integral of $\xi/(AB)$ divided by $(2\pi\ip)^5$ is $F(z)$. This follows by expanding the geometric series for $1/A$ and $1/B$ and taking the constant term. The coefficient of $z^n$ is exactly the factorial ratio in \eqref{seq}. In particular this gives a concrete candidate for the cyclic vector, namely the iterated residue of $\xi/(AB)$ on $Z_z$. For the residue interpretation of the integral, first integrate in $u_4$ at the pole of $B$ and then in $u_3$ at the small root of the resulting quadratic equation $A=0$. For sufficiently small nonzero $|z|$ these are the sole poles inside the respective circles: the apparent poles at $u_4=0$ and, after the first residue, at $u_3=0$ cancel. The root in the $u_3$-disc is simple and depends holomorphically on the remaining three circle variables and on $z$, by the implicit function theorem (the other root is near $1-u_1-u_2$). The residual cycle in $Z_z$ is its graph, with $u_4$ determined by $B=0$, over the three circles in $(u_1,u_2,v_2)$. On a sufficiently small simply connected open set of nonzero parameters these graphs are a continuous family of compact cycles and give a flat local homology class. Iterated residues identify the original integral with the period of the residue three-form on this class, up to the fixed factor $(2\pi\ip)^{-3}$ and the choice of orientation. This supplies an actual horizontal period, not merely a formal constant-term identity.

\subsection{The highest Hodge line away from the conifold}\label{high}
We check the Hodge level of the residue form entirely in characteristic zero. The following auxiliary cover is only used in this computation. Over a finite extension of the parameter field, write $z=\psi^{-7}$, and in the weighted projective space $\PP(1,1,1,1,1,2)$ with coordinates $X_1,X_2,X_3,X_4,U,V$, consider the complete intersection
\begin{equation}\label{aux}
 \sum_{i=1}^4X_i^3=4\psi UV\ \ \text{and}\ \ U^4+2V^2=3\psi X_1X_2X_3X_4.
\end{equation}
On its torus locus a map to $Z_z$ is given by
\[
 u_i=\frac{X_i^3}{4\psi UV},\qquad
 v_1=\frac{U^4}{3\psi X_1X_2X_3X_4},\qquad
 v_2=\frac{2V^2}{3\psi X_1X_2X_3X_4}.
\]
These satisfy the required equations because the product $1728u_1u_2u_3u_4v_1v_2^2$ equals $\psi^{-7}$. On the five-dimensional ambient tori the kernel of the map on rational logarithmic tangent spaces consists exactly of the weighted scaling direction. Indeed $3\,\dlog X_i=\dlog U+\dlog V$ for all $i$, and $4\,\dlog U=2\,\dlog V=\sum_i\dlog X_i$ imply that direction. Thus the monomial map, up to translation, is an isogeny of tori. In characteristic zero it is finite, \'etale and surjective. Its inverse image of $Z_z$ is precisely the torus locus of \eqref{aux}. The differential $\xi$ pulls back to a nonzero constant times the invariant torus form. The pullback of $\xi/(AB)$ is therefore a nonzero multiple of $\psi^2$ times the weighted adjunction form divided by the two equations in \eqref{aux}. In particular its iterated residue is a section of the canonical sheaf of the complete intersection.

The auxiliary complete intersection is the presentation in \cite[Table~4]{13} for these parameters, with the weights made explicit. For $\psi\ne0$ and $\psi^7\ne1$, this canonical section is regular on a resolution of \eqref{aux}. Here is a local verification. The singular point of the ambient weighted projective space does not belong to the complete intersection. The gradient of the first equation never vanishes there. If no $X_i$ is zero, proportionality of the two gradients implies that all $X_i^3$ are equal, that $U^4=V^2$, and then that $\psi^7=1$, a contradiction. If some $X_i$ vanishes, there is at least one other nonzero $X_j$. The proportionality factor must then vanish, so $U=V=0$ and exactly two $X_i$ are nonzero. At such a point the first equation eliminates one variable. In local coordinates the second equation is equivalent to
\[
 xy+u^4+2v^2=0.
\]

Blow up the origin. The strict transform is smooth away from the $u$-chart. In that chart its equation is
\[
 x'y'+u^2+2(v')^2=0.
\]
The unique remaining singularity is an ordinary double point, resolved by a second blow-up. Write $\pi_i:C_i\to C_{i-1}$ for these two local blow-ups and $E_i$ for their exceptional divisors on $C_i$. At each step the ambient center is a point of a smooth fourfold and the hypersurface has multiplicity two there. Adjunction gives
\[
 K_{C_i}=\pi_i^*K_{C_{i-1}}+(3-2)E_i\qquad(i=1,2).
\]
The first exceptional divisor is cut out by $u=0$ at the second center, so $\pi_2^*E_1=\widetilde E_1+E_2$. Thus the relative canonical divisor over $C_0$ is $\widetilde E_1+2E_2$. In particular the pulled-back residue form is regular on the resolution.

Let $\eta_z$ denote the iterated residue on $Z_z$. Choose a smooth projective compactification of $Z_z$ and work on any one of its components $Z'$. The finite surjective map on the torus loci above supplies a component of the cover dominating $Z'$. Take its smooth projective resolution and resolve the closure of the graph of the rational map to $Z'$. This gives a smooth projective variety $T$ and a proper, dominant, generically finite morphism $g:T\to Z'$. The form $g^*\eta_z$ is regular, being the pullback of the regular form just constructed.

The map $g$ is surjective by properness and dominance. For any prime divisor $D'$ of $Z'$, the inverse image $g^{-1}(D')$ therefore contains a point over the generic point of $D'$. Since $D'$ is Cartier and $g$ is dominant, the pullback is an effective Cartier divisor. A component $D''$ through such a point is therefore a prime divisor dominating $D'$. If $e$ is the ramification index there, the residue field extension at the two generic points is finite separable in characteristic zero. More explicitly, let $t$ and $v$ be uniformizers along $D'$ and $D''$ and write $g^*t=a v^e$ with $a$ a unit. Choose two functions $t_1,t_2$ whose residues form a separating transcendence basis on $D'$. Their pullbacks still have independent residue differentials on $D''$. In
\[
 \dd(g^*t)=e a v^{e-1}\dd v+v^e\dd a
\]
the first term therefore has order exactly $e-1$ after wedging with $\dd(g^*t_1)\wedge\dd(g^*t_2)$, while the second has order at least $e$. Writing $\eta_z$ as a rational multiple of $\dd t\wedge\dd t_1\wedge\dd t_2$ gives
\[
 \operatorname{ord}_{D''}(g^*\eta_z)
 =e\,\operatorname{ord}_{D'}(\eta_z)+e-1.
\]
A pole along $D'$ would give order at most $-1$ on the left. Hence $\eta_z$ has no divisorial poles and extends regularly to the smooth projective compactification. This conclusion descends from the finite extension of the parameter field by faithful flatness, taking the compactification over the original field before base change.

Under the blow-up isomorphism in cohomology and the Gysin sequence for the two deleted divisors, its class belongs to $\Fil^3$ of the weight-three part of the hypergeometric cohomology. To see the weight assertion explicitly, the blow-up formula in degree five has summands $H^5(B_z)$ and $H^3(Z_z)(-1)$. The first is Tate of weight ten. Each of the two deleted divisors is a product of a torus with a hyperplane complement (eliminate $v_1$ for $A=0$, and eliminate $u_4$ for $B=0$). Its degree-three cohomology is pure of weight six, so its Gysin image, after a Tate twist by $-1$, has weight eight. The outgoing term of the localization sequence, $H^4$ of the deleted divisors with twist $-1$, is pure of weight ten. Strictness for weights therefore gives an isomorphism from the weight-five part of $H^5$ of the blow-up to that of $H^5(X_z)$. After twisting by one, this identifies the latter with the weight-three part of $H^3(Z_z)$. In particular its Hodge indices are between zero and three. The period computation gives a nonzero class in its highest filtration step. The proper form on a compactification of $Z_z$ maps into the lowest weight part, and the above blow-up and localization maps are maps of variations of mixed Hodge structure on the smooth parameter base (equivalently they commute with the Gauss--Manin connection). Thus the period on the flat residual cycle continues to be a horizontal period after this identification, up to a constant. The rank and cyclic-module identification will be proved below.

\subsection{A proper semistable model}
We construct a proper model for the $p$-adic comparison. Set $x_1=1$ and eliminate $x_3$ in \eqref{affine}. In the six coordinates $x_2,x_4,x_5,x_6,x_7,x_8$ the resulting Laurent polynomial is
\[
 1+x_2+x_4+x_5+x_6+x_7+x_8-\frac{zx_2^3}{1728x_4x_5x_6x_7x_8^2}.
\]
Its eight exponent vectors are $0,e_1,\ldots,e_6$ and $(3,-1,-1,-1,-1,-2)$, where $e_i$ are the standard basis vectors of $\Z^6$. The augmented exponent matrix (with first row consisting of ones) has a maximal minor of determinant $1$ and kernel generated by the primitive relation $\gamma$ in the original order of the characters. Its reduction modulo any $p>3$ has rank seven and the unique relation still has all eight coefficients nonzero. Both signs occur at least twice in $\gamma$, so none of the eight points is a convex combination of the other seven (such a combination would give a relation with only one coefficient of one sign). Thus all eight are vertices, and every proper face of the Newton polytope is affinely independent in characteristic $p>3$.

Choose a smooth projective toric refinement of the normal fan of this polytope, using a fixed fan over $\Z[1/6]$. In the toric compactification the Laurent equation is a section of the line bundle associated with the polytope. On any boundary orbit its restriction, after division by a monomial, is the face polynomial. Its vanishing and the vanishing of all its logarithmic derivatives along that orbit would give a nonzero affine dependence between the face exponents, since their coefficients and the orbit coordinates are units for $z\ne0$. The character lattice of an orbit is a saturated sublattice of the full character lattice, so the independence over a field of characteristic $p>3$ also holds in the orbit lattice. Consequently the closure is smooth over the parameter along each boundary orbit and is transverse to every toric boundary stratum. The induced boundary in the hypersurface is a divisor with simple normal crossings, and the only interior singularity of a fiber is the double point already described.

After the base change $z=1+s^2$ and blowing up the double point in the total space, the central fiber is a union $Y\cup Q_5$ of the blow-up $Y$ of the singular hypersurface and a smooth five-dimensional quadric, meeting along a smooth four-dimensional quadric $Q_4$. This follows by taking the tangent cone of the equation at the double point. The smoothing parameter has nonzero linear coefficient before base change, and the transformed tangent cone after base change is a nondegenerate quadratic form in seven variables. In the blow-up charts the equation $s=0$ has two smooth components meeting transversally. All these constructions can be made over $\Zp$ for $p>3$, by blowing up the section given by the double point at $s=0$. The smoothness of the two quadrics and of the blow-up charts follows from nondegeneracy of the quadratic terms in every residue characteristic in question. At their intersection the morphism has the semistable local equation $s=xy$ up to a unit (which can be absorbed in one of the coordinates). In particular the morphism is flat and the total space is smooth over $\Zp$. It is projective, as the toric compactification, its base change and the blow-up are projective. The component $Y$ is geometrically irreducible by the geometric irreducibility of $X_1$ and the construction as a blow-up. The boundary divisors do not meet the double point.

\subsection{Boundary cohomology and the rank-four realization}\label{bdry}
We first show that, for the particular circuit of this paper, the boundary Gysin maps in degree five have zero source. We will also use the point-count calculation to identify the arithmetic realization at the singular parameter.

Let $\Lambda=\Z^6$ be the exponent lattice, and let $a_i$ ($1\le i\le8$) be the exponent vectors in the preceding subsection, indexed by the original characters $x_i$. The surjective homomorphism
\[
 \Z^8\longrightarrow\Z\oplus\Lambda,\qquad e_i\longmapsto(1,a_i)
\]
has kernel $\Z\gamma$. For a nonempty proper face $F$ of the Newton polytope, let $I$ index its vertices, choose $j\in I$, and set $d=|I|-1$. The complement of $I$ contains at least one index with $\gamma_i>0$ and one with $\gamma_i<0$, as is seen by applying a supporting affine function, zero on $F$ and strictly positive off it, to the relation $\gamma$. The vectors $a_i-a_j$ ($i\in I\setminus\{j\}$) are independent. Write $L_F$ for their lattice and $L_F^{\mathrm{sat}}$ for its saturation in $\Lambda$.

\begin{lemma}\label{facet}
The index $[L_F^{\mathrm{sat}}:L_F]$ is one except for the facet with complement $\{1,8\}$, where it is two.
\end{lemma}
\begin{proof}
Modulo the lattice spanned by $(1,a_i)$ for $i\in I$, the surjection above identifies the quotient with
\[
 \Z^{I^c}/\Z(\gamma_i)_{i\in I^c}.
\]
On the other hand, quotienting first by $(1,a_j)$ identifies the same quotient with $\Lambda/L_F$. Its torsion subgroup has order $\gcd(|\gamma_i|:i\in I^c)$, which is the asserted index. Since $I^c$ contains both signs and the positive coefficients are $1,1,1,1,1,2$, an index greater than one requires the complementary coefficients to be precisely $-4,2$. Conversely the affine function having values $1,2$ at $a_1,a_8$ respectively and zero at the other six points exists because its prescribed values are orthogonal to $\gamma$, the kernel of the augmented exponent matrix. It exposes the face with complement $\{1,8\}$. The six vertices are affinely independent, so it is a facet.
\end{proof}

We calculate the point counts on a toric boundary orbit $O$ over a finite field $\Fq$ of characteristic greater than three, with $z\in\Fq^\times$. Write $m=\dim O$. Its face polynomial, after division by the term belonging to $j$, gives the equation
\[
 1+\sum_{i\in I\setminus\{j\}}u_i=0\ \ \text{with}\ \ 
 u_i=(c_i/c_j)X^{a_i-a_j},
\]
where $c_i$ are the coefficients of the Laurent equation. The orbit character lattice is saturated in $\Lambda$, contains $L_F^{\mathrm{sat}}$, and splits as $L_F^{\mathrm{sat}}$ plus a free summand of rank $m-d$. The latter supplies a factor $(q-1)^{m-d}$ to the point count.

If the index is one, the $u_i$ are torus coordinates up to multiplication by constants. The count for the face equation is
\[
 P_d(q)=\frac{(q-1)^d-(-1)^d}{q}.
\]
This follows by additive character orthogonality, or by counting nonzero coordinates with prescribed nonzero sum. It is a polynomial in $q$ with integer coefficients, including $P_0=0$.

For the exceptional facet, $d=5$. The six coefficients $\gamma_i$ for $i\in I$ are odd, and the relation modulo two gives
\[
 \sum_{i\in I\setminus\{j\}}(a_i-a_j)\in2\Lambda.
\]
Together with the index two calculation, this says that $L_F^{\mathrm{sat}}$ is obtained from $L_F$ by adjoining one half of this sum (the half is not in $L_F$, by independence of its five generators). The torus map is thus the double cover on which $\prod_{i\in I\setminus\{j\}}(u_i/(c_i/c_j))$ has a square root. Put $C_F=\prod_{i\in I\setminus\{j\}}(c_i/c_j)$, and let $\kappa_q$ be the quadratic character of $\Fq^\times$. Over a point of the hyperplane complement, the number of lifts is $1+\kappa_q(C_F^{-1}\prod u_i)$. With $g$ the Gauss sum for $\kappa_q$ and a nontrivial additive character, orthogonality gives
\[
 \sum_{\substack{u_1,\ldots,u_5\in\Fq^\times\\u_1+\cdots+u_5=-1}}
 \kappa_q(u_1\cdots u_5)=\frac{g^6}{q}=\kappa_q(-1)q^2.
\]
Indeed the term of the additive-character expansion corresponding to zero is zero, and each nonzero term supplies $\kappa_q(t)^5 g^5$, followed by the last Gauss sum in the sum over $t$. Thus the exceptional count is $P_5(q)+\kappa_q(-C_F)q^2$. Including the torus factor, every boundary orbit count is a polynomial in $q$ plus, at most, an integer polynomial times a quadratic character of a nonzero coefficient expression. The formulas hold in every finite extension of the given field. For constants over $\Fq$ the quadratic character in $\F_{q^n}$ is the $n$th power of its value over $\Fq$.

In particular any smooth proper boundary divisor $D_i$ has zero odd cohomology. It is stratified by these same boundary orbits intersected with the hypersurface. Over every finite extension its point count is a finite integral linear combination of powers of numbers of the form $\pm q^a$ with $a$ an integer. By the trace formula and purity for smooth proper varieties \cite{7}, all eigenvalues on $H^j$ have absolute value $q^{j/2}$, so no odd-degree eigenvalue can occur. Here we use equality for all extension degrees. Finite multisets of nonzero eigenvalues with signed multiplicities are determined by their power sums (equivalently, by the logarithmic derivative of their zeta factors). There can be no cancellation of eigenvalues of an odd weight with those of any other degree. The smooth proper base change theorem and Betti comparison give the same vanishing in characteristic zero. More precisely the $D_i$ are smooth and proper over the connected base $\Spec\Z[1/6,z,z^{-1}]$. Their ranks are locally constant after inverting an auxiliary cohomology prime, and the calculation applies at every finite-field point. In particular $H^3(D_i)=0$ in characteristic-zero de Rham cohomology, and the smooth proper crystalline comparison gives the corresponding vanishing for the good-reduction fibers and their smooth proper families.

We next give the affine point-count identity that we need. Write $H_q(z)=H_q(\alpha,\{1,1,1,1\}\mid z)$ for the finite hypergeometric sum in \cite[Definition~1.1 and Theorem~1.3]{3}, distinct from the polynomial $H(x)$ in \eqref{ode}. The parameters are $(p_1,p_2)=(4,3)$ and $(q_1,\ldots,q_6)=(1,1,1,1,1,2)$, with $M=1728$. The change $y_i=-x_{i+2}$ identifies \eqref{affine} with the equations of \cite[(1.1)]{3}, at their parameter $\lambda=z/1728$. The normalization is therefore exactly theirs, without a parameter twist. We claim
\begin{equation}\label{count}
 \#X_z(\Fq)=-qH_q(z)+\frac{(q-1)^6-q-1}{q}-q^2\kappa_q(z/1728)
 \quad(z\ne0).
\end{equation}
For a verification combine the affine count \cite[Proposition~4.3]{3} with their Theorem~1.3, which do not require $z\ne1$. In their notation $s(0)=2$, $s((q-1)/2)=1$, and $s(m)=0$ otherwise, since the common polynomial factor of $(T^4-1)(T^3-1)$ and $(T^2-1)(T-1)^5$ is $(T^2-1)(T-1)$. Let $G_m$ denote the product of the eight Gauss sums with exponents $(4m,3m,-m,-m,-m,-m,-m,-2m)$ times the multiplicative character at $-\lambda$ to the power $m$. The affine formula is $(q-1)^6/q+(q(q-1))^{-1}\sum_m G_m$. The formula for $-qH_q(z)$ is $(q(q-1))^{-1}\sum_m q^{s(m)}G_m$. Now $G_0=1$ because the Gauss sum of the trivial character is $-1$, whereas $G_{(q-1)/2}=q^3\kappa_q(\lambda)$ by $g^2=\kappa_q(-1)q$. Subtraction gives \eqref{count}. In particular the correction to $-qH_q(z)$ consists entirely of even-weight terms. The nonsingular-completion statement of \cite[Theorem~1.5]{3}, which excludes $z=1$, is not used here.

Denote the proper toric compactification before the quadratic base change by $\Xbar$. Its restriction to $\Spec\Z[1/6,z,1/(z(z-1))]$ is smooth and proper over that base. Its degree-five cohomology has rank four. To see this without any identification of its differential module, fix a rational prime $q>5$ with $q\equiv1\pmod{12}$ and take the smooth parameter $z=2$, with an auxiliary cohomology prime different from $q$. Over $\Fq$ the four numerator characters are nontrivial and disjoint from the four trivial denominator characters. Katz's middle-extension hypergeometric sheaf is lisse of rank four and pure of weight seven before the canonical normalization, on $\Gm\setminus\{1\}$ (\cite[Section~8.2, Theorem~8.4.2]{10}, also \cite[proof of Theorem~4]{13}). In the conventions of \cite[(29)--(30)]{13}, $H_q(z)=-H_q^K(z^{-1})/G_q$, where $H_q^K$ is the unnormalized sum in (29) and $G_q=\prod_{j=1}^4 g(\omega_q^{(q-1)\alpha_j})g(\mathbf1)$, with $\omega_q$ a generator of the multiplicative characters. Here the factors $\omega_q^{4k}(-1)$ in (29) and $(-1)^4$ in (30) are both trivial. Katz's unnormalized sheaf has trace $(-1)^7 H_q^K$. Inversion of the parameter does not change its lisse rank or weight. The factor $G_q$ is the product of two pairs of inverse-character Gauss sums and four trivial ones, so $|G_q|=q^2$. With characters lifted by the norm and the additive character by the trace, Hasse--Davenport gives $G_{q^n}=G_q^n$ (there are eight factors). Equivalently this is the canonical normalization in \cite[proof of Theorem~4]{13}. Its trace thus has weight three. The sum in (30) is that of \cite[Definition~1.1]{3}. Thus $H_{q^n}(2)$ is the trace of the $n$th power of a rank-four weight-three Frobenius for all $n\ge1$. By \eqref{count} and the boundary counts, the odd-weight contribution to the point count of $\Xbar_2$ is precisely $-q^nH_{q^n}(2)$, a contribution of weight five. Purity and power-sum uniqueness as above show that $\dim H^5(\Xbar_2)=4$. Smooth proper base change and comparison imply the same rank for the characteristic-zero family on the connected smooth base.

In ordinary cohomology the kernel of the map $H^5(\Xbar)\to H^5(X)$ is the sum of the divisor Gysin images of $H^3(D_i)(-1)$, as follows from the weight spectral sequence for the simple normal crossing compactification \cite{15}. These sources vanish by the boundary calculation. Its image is $W_5H^5(X)$. Thus in our case the desired normalized realization is simply
\begin{equation}\label{realization}
 \cH=H^5(\Xbar)(1)\simeq W_5 H^5(X)(1).
\end{equation}
Here cohomology of families means relative cohomology. The right-hand identification is used in characteristic zero. In particular all issues of extending a nonzero boundary image and taking its quotient in logarithmic cohomology are absent.

By the period and residue calculation, the de Rham realization in \eqref{realization} contains the specified class $\omega$ in $\Fil^3$, with nonzero period $F(z)$ up to a constant. Its annihilator in $\Q(z)[\theta]$ has monic minimal order at most four because the cohomology has rank four. It annihilates this period. The monic minimal annihilator of $F(z)$ has order four because $L$ is irreducible (\cite{2}, the numerator and denominator parameters are disjoint modulo integers). Hence the annihilator is the monic normalization of $L$ and $\omega$ is cyclic. This identifies the differential module $\cD$ with $\cH$. The identification is regular and invertible throughout $z\ne0,1$. Both connections are regular there, and a rational horizontal matrix cannot have a pole at a regular point, since its derivative would have strictly higher pole order than either product with a regular connection matrix. Apply the same argument to the inverse. In particular the cyclic basis is a regular frame on the entire smooth base. The Hodge indices of $\cH$ lie between zero and three by the preceding blow-up computation.

\subsection{Logarithmic Frobenius and the two lifts}\label{lifts}
We use $K=\Qp$, $W=\Zp$ and $k=\Fp$. Let $f:\cX\to\mathcal S$ be the semistable family constructed above after base change and blow-up, where $\mathcal S$ is the open $s$-line over $W$ obtained by deleting $1+s^2=0$. The log structures are those of the divisors $s=0$ and $f^{-1}(0)$. Write $S_0=Y\cup Q$ for its fiber at $s=0$, where $Q=Q_5$, $E=Y\cap Q=Q_4$. Subscripts $k$ and $K$ mean reduction and generic fiber over $W$.

\begin{proposition}\label{geomfrob}
The geometric Frobenius of \eqref{realization} is defined over $E_p$. The logarithmic Frobenius of the semistable family with lift $s\mapsto s^p$ satisfies condition \textup{(i)} of Proposition~\ref{logcrit}.
\end{proposition}
\begin{proof}
We apply the relative log-crystalline, log-convergent and log-analytic comparison of Chiarellotto and Tsuzuki to $f_k$ \cite[Section~2, Theorems~3.3--3.5, 3.7--3.8, 3.11, 3.13 and 3.15]{6}. Its hypotheses are satisfied. The field $k$ is finite and perfect, $\mathcal S_k$ is a smooth curve, $\cX_k$ is smooth, $f_k$ is proper and flat, is smooth off $s=0$, and its exceptional fiber is a reduced simple normal crossing divisor. The logarithmic morphism is proper and log smooth, integral and of Cartier type, as for the standard semistable charts $\N\to\N^2$, $1\mapsto(1,1)$ (and the identity chart away from the crossing). The given lift is proper log smooth over the lifted log curve, and $s\mapsto s^p$ is a lift of Frobenius on its formal completion.

For the comparison with the chosen lift, the log-crystalline and log-convergent complexes for the structural isocrystal are computed by the relative log de Rham complex on a log-smooth embedding. The strict reduction immersion into the given log-smooth formal lift is such an embedding. At each finite level the reduction into the log-smooth lift modulo $p^n$ has defining ideal generated by $p$, with the already specified base divided powers, so no extra PD variables are needed. Its relative log tube is its rigid generic fiber. The log-crystalline and log-analytic Poincar\'e lemmas and independence of embedding therefore identify this complex after inverting $p$ with the relative logarithmic de Rham complex of the specified algebraic family, analytified. This computation of the underlying complex does not require a global Frobenius lift on the total space. The invertible horizontal Frobenius is induced intrinsically on log-crystalline cohomology by relative Frobenius, using log-smooth local lifts or a Hyodo--Kato embedding system as in \cite[(7), Theorem~3.3]{6}. Their comparison gives the log-convergent stratification as well as the connection. Theorems~3.4, 3.7 and 3.15 of \cite{6} give the identification at the lifting $s=0$ with log-crystalline cohomology over $W^\times$, the log point $1\mapsto0$, compatible with residue and Frobenius. The residue is nilpotent by their Theorem~5.1. In particular the lattice on the formal disc is the canonical logarithmic extension of the algebraic connection: after the identification on the punctured disc in Section~\ref{bdry}, this follows from the uniqueness of the nilpotent-residue extension proved in Section~5. We take the analytification of this relative logarithmic de Rham bundle on the open $s$-disc as the bundle in Proposition~\ref{logcrit}. On the punctured disc the identification is the algebraic one, and at zero it is the unique identification of nilpotent-residue lattices. In particular the cyclic section is analytic on the whole disc: it is algebraic and regular on the punctured smooth base and belongs to the canonical lattice at zero. After Tate twist by one it is the logarithmic bundle of $\cH$, with its full invertible Frobenius. There is no Gysin quotient in this comparison by Lemma~\ref{facet} and its consequence in Section~\ref{bdry}.

\smallskip
\noindent\emph{The smooth family and the common domain.}
Before the quadratic base change, put $A_0=W[z,1/(z(z-1))]$, $A_K=A_0\otimes_W K$, and let $A_K^\dagger$ denote the weak completion of $A_0$ tensored with $K$. The family $\Xbar\to\Spec A_0$ is smooth and proper by Sections~6.2--\ref{bdry}. Thus it satisfies assumption (SP) in \cite[Definition~3.1]{20}, with $\Delta(z)=z(z-1)$. For the lift $\sigma(z)=z^p$, relative rigid cohomology and its comparison with de Rham cohomology \cite[Section~3.1, (3.1)]{20} give
\[
 H^5_{\rig}(\Xbar_k/\Spec(A_0/p))(1)
 \simeq H^5_{\mathrm{dR}}(\Xbar_K/\Spec A_K)(1)
            \otimes_{A_K}A_K^\dagger .
\]
The linearized Frobenius $\vf_\sigma:\sigma^*\cH\to\cH$ is an invertible horizontal map over $A_K^\dagger$. The cyclic frame $e_i=\theta^i\omega$ for $0\le i\le3$ is an algebraic basis over $A_K$ by Section~\ref{bdry}. Hence both the matrix of this map and that of its inverse in these bases have entries in $A_K^\dagger$. By the description of this ring in \cite[Section~3.1]{20}, increasing $R<1$ in Lemma~\ref{mat} if necessary makes all these entries analytic on $V_R$.

On the smooth-reduction tube
\[
 U_z=\{|z|_p=|1-z|_p=1\}
\]
this structure restricts to the ordinary smooth proper crystalline Frobenius. Indeed, on restriction to this tube the relative rigid and convergent comparisons compute the same relative de Rham complex of the smooth proper lift. The maps induced by relative Frobenius agree there by functoriality, as can also be seen by using the same local Frobenius lifts in the two computations. The affinoid algebra $K\langle z,z^{-1},(z-1)^{-1}\rangle$ embeds in $E_p$ via the Gauss norm. For polynomials in these generators the Gauss norm equals the supremum norm on the tube, since the reduction of a Gauss-normalized nonzero rational function of this form is nonzero at some point of $\bar k\setminus\{0,1\}$. Taking completions proves the first assertion.

\smallskip
\noindent\emph{Uniqueness up to a constant.}
For background on Frobenius structures and their uniqueness, see \cite{4,5,8,9}. We use the criterion in \cite{19} and verify its hypotheses on $V_R$. In the row convention for the images of the basis elements write
\[
 \vf_\sigma^{-1}(e_i)=\sum_{j=0}^3 P_{ij}\,\sigma^* e_j .
\]
Horizontality gives $\theta P=A(z)P-pP A(z^p)$, precisely \eqref{matrix}. Thus $M^t$ and $P^t$ in the usual column convention represent horizontal isomorphisms from $\cD$ to $\sigma^*\cD$. In particular $M^{-t}$ and $P^{-t}$ represent Frobenius structures on $\cD$ in the sense of \cite[Definition~2.3.3]{19}. The complement of $V_R$ in the projective line consists of the three closed discs of radius $R<1$ about $0,1,\infty$, using the coordinate $1/z$ at infinity.

We check the hypotheses of \cite[Lemma~2.3.6]{19} for this connection. First consider the open unit disc $|z+1|_p<1$ contained in $V_R$. There is a fundamental solution $Y$ of $\theta Y=A(z)Y$ with $Y(-1)=I$ on some disc of positive radius. Indeed the coefficients of $A(z)/z$ are analytic at $-1$, and the power series recursion bounds the norm of the $n$th coefficient of $Y$ by $C^n|n!|_p^{-1}$ for a fixed $C$. Since $p$ is odd, $\sigma(-1)=-1$. On each closed subdisc $|z+1|_p\le t<1$,
\[
 |z^p+1|_p\le\max\{p^{-1}t,t^p\}.
\]
The iterates of this bound tend to zero. By \eqref{matrix},
\[
 Y(z)=M(z)Y(z^p)M(-1)^{-1}
\]
where both sides are defined near $-1$, since the right-hand side satisfies the same system and has the same initial value. Iterating the right-hand side gives an invertible fundamental solution on every such closed subdisc. The solutions agree on overlaps by uniqueness at $-1$. This trivializes the dual connection on the open unit disc, hence also $\cD$.

The three singularities $0,1,\infty$ have distinct reductions and are regular singular. The scalar exponents are $0,0,0,0$ at zero, $0,1,1,2$ at one and the four elements of $\alpha$ at infinity. They belong to $\Z_{(p)}$, a condition unchanged by duality or integral shifts. Finally, the hypergeometric irreducibility criterion \cite{2} applies since no numerator parameter differs from a denominator parameter by an integer. It gives absolute irreducibility in characteristic zero, hence irreducibility over $\Qp(z)$. Indeed any putative factorization would already be defined over a finitely generated subfield of $\Qp$ admitting an embedding into $\CC$.

Kedlaya's uniqueness lemma \cite[Lemma~2.3.6]{19} now yields, after taking inverse transposes,
\[
 M=cP\quad\text{on }V_R,\qquad c\in\Qp^\times .
\]
This comparison is independent of Proposition~\ref{logcrit} and uses no normalization at the singular fiber.

\smallskip
\noindent\emph{Changing the lift.}
Choose $\rho\in|\overline{K}^\times|_p$ with
\[
 \max\left\{R^{1/2},p^{-1/(2(p-1))},p^{-1/(4p)}\right\}<\rho<1
\]
and consider the affinoid
\[
 \cA_\rho=\{\rho\le |s|_p\le1,\quad |1+s^2|_p=1\}.
\]
If necessary the affinoid can be formed after a finite coefficient extension. After adjoining the two roots of $1+s^2$, it is a closed disc with the open disc about zero of radius $\rho$ and the open unit discs about these two roots removed. The three removed discs are disjoint since $p>2$; thus this affinoid is geometrically connected. The map $z=1+s^2$ takes $\cA_\rho$ into $V_R$ since $|1-z|_p=|s|_p^2\ge\rho^2>R$. Put $a(s)=s^p$ and $b(s)=s^pu(s)$, where $u(s)=(((1+s^2)^p-1)/s^{2p})^{1/2}$ is the branch near one. The estimate
\[
 \left|\frac{(1+s^2)^p-1}{s^{2p}}-1\right|_p
 \le p^{-1}|s|_p^{-2(p-1)}<1
\]
gives the analytic branch of the square root near one, since $p>2$. In particular $|u-1|_p<1$, $|a|_p=|b|_p=|s|_p^p$ and
\[
 |1-(1+s^2)^p|_p=|s|_p^{2p}\ge\rho^{2p}>p^{-1/2}.
\]
Both lifts take values in the rigid base since $|1+a(s)^2|_p=|1+b(s)^2|_p=1$, the first equality following by reduction when $|s|_p=1$ and trivially when $|s|_p<1$.

In the exactification of the logarithmic diagonal, the coordinates can be taken to be $s_1$ and the invertible ratio $v=s_2/s_1$. The ideal of the diagonal is $(v-1)$. The substitution $(s_1,v)=(a(s),u(s))$ thus lands in its tube, since $|u(s)-1|_p<1$. By definition of the log-convergent stratification, its pullback gives the horizontal isomorphism $\ve_{a,b}:a^*\cD_{\log}\to b^*\cD_{\log}$ used in Section~5. Define $\vf_b^{-1}=\ve_{a,b}\circ\vf_a^{-1}$ throughout $\cA_\rho$. On its subdomain $|s|_p=1$ this agrees with the pullback of $\vf_\sigma^{-1}$, by functoriality of the relative comparison on the smooth-reduction tube and the change-of-lift isomorphism, since $1+b(s)^2=(1+s^2)^p$.

In the pullback cyclic frames, the matrix of $\vf_b^{-1}$ and $M(1+s^2)$ are analytic on $\cA_\rho$. On $|s|_p=1$ the first equals $P(1+s^2)=c^{-1} M(1+s^2)$. By the identity principle on the connected affinoid this equality holds on all of $\cA_\rho$, in particular for $\rho\le |s|_p<1$. This is condition (i) of Proposition~\ref{logcrit}.
\end{proof}

\subsection{A two-component filtered specialization comparison}\label{filcomp}
We now give the filtered comparison on the limiting fiber. The need for the following argument is that an identification of Frobenius characteristic polynomials by itself would not identify Hodge filtrations.

Let
\[
 C=H^5_{\mathrm{log\text{-}crys}}((S_{0,k},M_{S_{0,k}})/W^\times)\otimes_W K,
\]
equipped with its residue $N_C$ and with the Hodge filtration from the relative log de Rham complex of the given lifted fiber $S_{0,K}$. Under the preceding relative comparison the limiting fiber of $\cH$ is $D=C(1)$, with the shifted Hodge filtration. In particular $N_D$ and $N_C$ have the same rank, equal to one, and square zero by Section~5.

\begin{lemma}\label{special}
There is a canonical isomorphism
\begin{equation}\label{filiso}
 \frac{\ker N_C}{\im N_C}\simeq H^5_{\crys}(Y_k/W)\otimes_W K
\end{equation}
of filtered Frobenius modules, where the filtration on the right is transported from the de Rham cohomology of the specified smooth proper lift $Y_K$.
\end{lemma}
\begin{proof}
Let $\gamma:H^5_{\rig}(S_{0,k}/K)\to C$ be the specialization map of the $p$-adic Clemens--Schmid sequence of \cite[(1) and Section~5, proof of exactness]{6}. This map is Frobenius-equivariant, its image is $\ker N_C$, and $N_C$ is the logarithmic residue. Let $\pi:H^5_{\rig}(S_{0,k}/K)\to H^5_{\crys}(Y_k/W)\otimes_W K$ be restriction. We check explicitly that the comparison for $\gamma$ and $\pi$ uses the same characteristic-zero lift and is filtered.

Write $J^\bullet$ for the relative logarithmic de Rham complex of $S_{0,K}$ over the log point $K^\times$. It is the restriction of the relative logarithmic de Rham complex of the total family. Its terms are locally free on $S_{0,K}$ by relative log smoothness, or by the basis $\dlog x,\dd u_1,\ldots,\dd u_4$ in the local equation $xy=s$ (the $u_i$ are transverse smooth coordinates). The two-component resolution of the ordinary structure sheaf gives the termwise exact sequence of complexes
\begin{equation}\label{resolve}
 0\longrightarrow J^\bullet\longrightarrow J^\bullet|_{Y_K}\oplus J^\bullet|_{Q_K}
 \longrightarrow J^\bullet|_{E_K}\longrightarrow0.
\end{equation}
Here the last arrow is the difference of restrictions. Restriction of the differential is well defined. At a crossing with equation $xy=s$, one has $\dd x=x\,\dlog x$, $\dd y=y\,\dlog y$, and $\dlog y=-\dlog x$ relative to the base. Thus the differential preserves the ideals of the two components and their intersection. Restriction also preserves the filtration by form degree.

The Hodge-theoretic de Rham cohomology of the proper normal-crossing variety $S_{0,K}$ is computed by the simple complex of the two-term diagram
\begin{equation}\label{simp}
 \Omega^\bullet_{Y_K}\oplus\Omega^\bullet_{Q_K}\longrightarrow\Omega^\bullet_{E_K},
\end{equation}
with the Hodge filtration by de Rham degree, independently of the diagram degree. The ordinary-to-logarithmic morphisms
\begin{equation}\label{square}
 \begin{CD}
 \Omega^\bullet_{Y_K}\oplus\Omega^\bullet_{Q_K} @>>> \Omega^\bullet_{E_K}\\
 @VVV @VVV\\
 J^\bullet|_{Y_K}\oplus J^\bullet|_{Q_K} @>>> J^\bullet|_{E_K}
 \end{CD}
\end{equation}
are induced by K\"ahler differentials. They are well defined at the crossing by the displayed local formulas. For example the differential of an equation defining $Y_K$ has zero image on $Y_K$. Away from the crossing they are the usual ordinary relative differentials. In particular this diagram is filtered.

We verify that \eqref{square} computes the crystalline specialization. Use the $p$-adic completion of the smooth $W$-scheme $\cX$ with the log structure of the divisor $S_0$ as an exact log-smooth embedding for $S_{0,k}$. For computations of the underlying comparison maps one may use this embedding without a Frobenius lift. To compute the Frobenius-compatible map itself one can pass to a common refinement with the Hyodo--Kato embedding system of \cite{6}. The maps of complexes below are natural for those refinements, by the ordinary and logarithmic Poincar\'e lemmas. In particular we do not assert that the chosen lift of the total space admits a global Frobenius endomorphism. Its underlying scheme is smooth over $W$, by the local equation $xy=s$. Denote the tube of $S_{0,k}$ in this embedding by $V$ and the tubes of $Y_k,Q_k,E_k$ by $V_Y,V_Q,V_E$. They form an admissible covering $V=V_Y\cup V_Q$ with intersection $V_E$. For example, in the local equation $xy=s$, the tube is exhausted by $|xy|_p\le r$ with $r<1$, and on each such subdomain the two conditions $|x|_p\le\sqrt r$ or $|y|_p\le\sqrt r$ give an admissible refinement. Ordinary rigid cohomology is computed by the ordinary de Rham complex on these tubes. The map defining $\gamma$ in \cite[(26), (2), (3) and Remark~4.14]{6} is the passage from ordinary to logarithmic differentials on an exact embedding, followed by passage to relative logarithmic cohomology over the log point. For our embedding and proper log-smooth lift over $W^\times$, the latter cohomology is computed by $J^\bullet$ by the log de Rham comparison. In our embedding the composite is induced by the following maps of complexes on the tube $V$ and then on its central fiber,
\begin{equation}\label{tube}
 \Omega^\bullet_V\longrightarrow\Omega^\bullet_V(\log S_{0,K})
 \longrightarrow\Omega^\bullet_{V/{]0[}}(\log S_{0,K})
 \longrightarrow J^\bullet .
\end{equation}
Here $]0[$ denotes the tube of the point $s=0$ in the base. The middle arrow is the projection killing $\dlog s$, and the final arrow is relative de Rham restriction to the fiber at the lifted point $s=0$. These are maps of complexes of sheaves (with direct image from the fiber understood for the last map). In particular the last arrow is defined on the quotient by base logarithmic differentials; the ideal $(s)$ is stable under the relative differential. The composite therefore involves no comparison between different choices of characteristic-zero central fibers. The first arrow is the ordinary-to-logarithmic map in \cite[(26), (2)]{6}. The other two give the map from absolute log-convergent to relative log-crystalline cohomology in \cite[(3)]{6}, using the base-change comparison of \cite[Theorems~3.7 and 3.15]{6}. In fact Chiarellotto and Tsuzuki construct the second arrow of the cohomological specialization by passing from absolute to relative log de Rham cohomology and then evaluating the resulting horizontal section at the lifted point $s=0$ (see the exact sequence preceding their (3)). Thus the map on global hypercohomology is indeed the composite in \eqref{tube}. Since the central immersion into our log-smooth lift is exact, its log tube is the ordinary tube used here. Thus no independent choice of log tube or of a lift enters the composite. In particular the map is multiplicative and natural for the smooth boundary families as well.

Now compute the source by the two-tube restriction diagram and the target by \eqref{resolve}. For each $T=Y,Q,E$, restriction of ordinary forms from $V_T$ to $T_K$ induces the ordinary rigid/de Rham comparison isomorphism on cohomology, since $T$ is a smooth proper lift of $T_k$. This is the usual smooth-lift comparison (cf.\ \cite{1,12}, equivalently the tube Poincar\'e lemma followed by proper GAGA). These restriction maps commute with the arrows of the two-tube diagram. The restriction of ordinary forms on $V_T$ to $J^\bullet|_{T_K}$ factors through $\Omega^\bullet_{T_K}$. A form vanishing as an ordinary differential on $T_K$ maps to zero, since the defining equations of $T_K$ and their differentials vanish in the relative log restriction. More explicitly, on a pair of compatible tube neighborhoods of the two components, the two restriction-to-fiber maps commute with the restriction to the intersection. Taking the simple complex, or its derived global sections, consequently identifies the ordinary cohomological source with the simple complex of \eqref{simp}, and identifies the target with the simple complex in the bottom row of \eqref{square}, using the termwise exact resolution \eqref{resolve}. The projections from the ordinary tube forms to the logarithmic relative forms and their restrictions give precisely the two vertical arrows in \eqref{square}. This proves the commutative comparison also for the connecting maps of the two-component diagrams; it is not merely a comparison on each individual component. No comparison of Hodge filtrations on a general singular crystalline variety is being assumed. The Hodge filtration on its rigid cohomology here is the one calculated by the smooth proper strata of the specified lift. Under this identification, $\gamma$ is precisely \eqref{square}. Moreover $\pi$ is the usual projection to $\Omega^\bullet_{Y_K}$ in \eqref{simp}, by the same functorial comparison.

It follows from \eqref{square} that $\gamma$ is filtered for the filtration on the source specified above and the relative log de Rham filtration on $C$. The map $\pi$ is strict for these filtrations. After comparison with the algebraic complexes over $\Q$ and extension to $\CC$, it is the restriction morphism of the mixed Hodge structures of the proper central fiber and the smooth component $Y$ (cf.\ \cite{15}). Strictness descends to the stated de Rham filtrations over $K$. We do not need to use strictness of $\gamma$ at this stage.

We now establish the underlying Frobenius isomorphism. The two-component rigid Mayer--Vietoris sequence is
\[
 H^4_{\rig}(Y_k)\oplus H^4_{\rig}(Q_k)\longrightarrow H^4_{\rig}(E_k)
 \longrightarrow H^5_{\rig}(S_{0,k})\xrightarrow{\pi}H^5_{\rig}(Y_k)\longrightarrow0.
\]
Here and below the coefficients are $K$. The varieties $Y_k,Q_k,E_k$ are smooth proper and $H^5(Q_k)=H^5(E_k)=0$ since smooth quadrics have no odd cohomology. The kernel of $\pi$ is pure of Frobenius weight four, and its quotient is pure of weight five, by crystalline purity for smooth proper varieties (\cite[Theorem~1]{11}, via the rigid/crystalline comparison) and Frobenius equivariance. The rank of $N_C$ is one and $N_C^2=0$ by the identification $D=C(1)$ and the indicial and local-solution calculation in Section~5. Thus no assertion about a residue on a further quotient is necessary. By \cite[Theorem~5.1]{6}, the monodromy filtration centered at five on $C$ is its Frobenius weight filtration. Thus
\[
 W_4 C=\im N_C,\qquad W_5 C=\ker N_C,
\]
and $W_4 C$ and $W_5 C/W_4 C$ have weights four and five, respectively. Since $\gamma$ is Frobenius-equivariant and maps onto $\ker N_C$, spectral separation by weight gives
\[
 \gamma(\ker\pi)=\im N_C.
\]
In detail, the image of $\ker\pi$ can have only weight four. Conversely the weight-four generalized eigenspaces of the source surject onto those of the target of this surjection, since the weight-five quotient has no eigenvalue of weight four. This gives a surjective Frobenius map
\[
 j:H^5_{\crys}(Y_k/W)\otimes_W K\longrightarrow \ker N_C/\im N_C.
\]
It is filtered because $\pi$ is strict and $\gamma$ is filtered. Explicitly, the induced filtration on the target is
\[
 \Fil^a(\ker N_C/\im N_C)
 =\big((\Fil^a C\cap\ker N_C)+\im N_C\big)/\im N_C.
\]
A class in $\Fil^a H^5(Y)$ admits a lift in $\Fil^a H^5_{\rig}(S_{0,k})$, and its image under $\gamma$ belongs to $\Fil^a C\cap\ker N_C$. Different lifts differ by a class in $\ker\pi$, whose image lies in $\im N_C$. This is the claimed filtered map on the quotient.

It remains to verify that $j$ is a strict isomorphism. For this dimension calculation, apply Steenbrink's weight spectral sequence of mixed Hodge structures to the specified algebraic lift over $\CC$ (\cite{17}, \cite[Chapter~11]{15}). The limiting Hodge filtration here is the relative logarithmic de Rham filtration. The monodromy weight filtration centered at five agrees with the weight filtration on the limit, whose weight-five part modulo weight four has the induced Hodge filtration. In row five the central term is $H^5(Y)\oplus H^5(Q)$ and the two neighboring terms are $H^3(E)(-1)$ and $H^5(E)$, both zero. There are no terms from triple intersections. Degeneration at the second page therefore identifies the weight-five graded piece, with its Hodge filtration, with $H^5(Y)$. All of the de Rham complexes and the nilpotent residue are defined over $\Q$, and the resulting equalities of dimensions of the filtration steps hold after extension of scalars to $K$. Consequently $j$ is a bijection and the dimensions of its source and target filtration steps agree for every $a$. Since it is filtered, it is strict. Its inverse gives \eqref{filiso} as an isomorphism of filtered Frobenius modules. This argument uses the characteristic-zero spectral sequence for Hodge dimensions only, and the $p$-adic weight theorem for the Frobenius-compatible specialization.
\end{proof}

After twisting Lemma~\ref{special} by one, we have the filtered Frobenius isomorphism
\begin{equation}\label{twist}
 \frac{\ker N_D}{\im N_D}\simeq \big(H^5_{\crys}(Y_k/W)\otimes_W K\big)(1).
\end{equation}
We use the convention that the Tate twist on the right applies to the whole cohomology space.

\subsection{Complex multiplication and the stable line}\label{cm}
The following arithmetic argument uses point counts of the specified proper resolution $Y$. For any auxiliary cohomology prime $\ell$ set
\[
 V_\ell=H^5_{\et}(Y_{\overline{\Q}},\Q_\ell)(1).
\]
It has rank two by Lemma~\ref{special} and smooth proper comparison of cohomology dimensions. Let $L_0=\Q(\zeta_{12})$, $K_0=\Q(\sqrt{-3})$. Let $V_{f,\ell}$ denote the cohomological-convention representation of the weight-four normalized eigenform $f_0(\tau)=\eta(3\tau)^8$, so that its geometric Frobenius traces are $a_q(f_0)$ and its eigenvalues have weight three at unramified primes $q\ne\ell$.

We show
\begin{equation}\label{restriction}
 (V_\ell|_{G_{L_0}})^{\mathrm{ss}}\simeq
 (V_{f,\ell}|_{G_{L_0}})^{\mathrm{ss}}
\end{equation}
after extending coefficients to $\overline{\Q}_\ell$. For this purpose choose rational primes $q>5$, $q\ne\ell$, split completely in $L_0$. All equations and the fixed split toric fan are defined over $\Z[1/6]$ and the resolution $Y$ has smooth proper reduction at these primes. Its point count is the affine count at $z=1$, plus the counts of the toric boundary strata, plus $\#E(\Fq)-1$ for replacing the node by the exceptional four-dimensional quadric. Every correction to $-qH_q(1)$ is the trace of a fixed virtual $\ell$-adic representation $T_\ell$ all of whose constituents have even weight. Indeed the polynomial terms in \eqref{count} and the boundary counts correspond to integral linear combinations of Tate representations, the terms involving $\kappa_q(c)$ for fixed $c\in\Q^\times$ to the same Tate representations twisted by the quadratic character of $\Q(\sqrt c)$, and the quadric term to the alternating cohomology of $E$ minus one. These statements hold outside the finitely many primes of bad reduction of the constants (in this construction only $2$ and $3$ can divide nonzero Laurent coefficients at $z=1$). A polynomial with integer coefficients in $q$ is interpreted by this Tate convention even if some coefficients are negative. Smooth quadrics have only even cohomology. Thus the trace formula gives
\[
 \sum_{i=0}^{10}(-1)^i\Tr\big(\Frob_q\mid H^i_{\et}(Y_{\overline{\Q}},\Q_\ell)\big)
 =-qH_q(1)+\Tr(\Frob_q\mid T_\ell).
\]
Here and in this subsection $\Frob_q$ means geometric Frobenius. By \cite[Theorem~2, Table~1 and Section~7]{13}, whose character-sum normalization (30) is that of \cite[Definition~1.1]{3} at these split primes,
\[
 H_q(1)=a_q(f_0)+\chi_\alpha(q)q,
\]
where $\chi_\alpha$ is their quadratic Dirichlet character (possibly trivial). This is the only modular trace identity used in the point count. We need not identify its rank-one term as a subspace of cohomology. Consequently there is equality of virtual characters at the split rational primes
\begin{equation}\label{chars}
 \sum_{i=0}^{10}(-1)^i\Tr(\Frob_q\mid H^i(Y))
 =\Tr\big(\Frob_q\mid -V_{f,\ell}(-1)-\chi_\alpha(-2)+T_\ell\big).
\end{equation}
In this expression a minus sign denotes a virtual representation, and $\chi_\alpha(-2)$ denotes the one-dimensional representation with Tate twist $-2$.

The split-prime Frobenius classes are dense in $G_{L_0}$ for testing continuous characters invariant under conjugation by $G_\Q$. Indeed, in each finite Galois quotient of $G_\Q$ through which the quotient by $G_{L_0}$ factors, every class contained in the subgroup fixing $L_0$ is represented by such primes, by Chebotarev. Thus \eqref{chars} holds as an equality of continuous characters restricted to $G_{L_0}$, and Brauer--Nesbitt gives equality of the corresponding virtual semisimplified representations over $\overline{\Q}_\ell$. We may extract weight five in this equality. Cohomology of the smooth proper $Y$ in degree $i$ is pure of weight $i$ at every good prime away from $\ell$, $V_{f,\ell}(-1)$ has weight five, and the other right-hand terms have even weights. Subquotients have the same weights at unramified places, and two pure constituents of different weights cannot be isomorphic, as is seen at any common good prime split in $L_0$. Weight five therefore gives
\[
 [H^5(Y)|_{G_{L_0}}]=[V_{f,\ell}(-1)|_{G_{L_0}}]
\]
in the Grothendieck group of finite-dimensional representations, proving \eqref{restriction}. This works for every $\ell$, including $\ell=p$, without requiring Katz's global specialization theorem for a coefficient prime with any particular congruence.

The eigenform $f_0$ has CM by $K_0$ \cite[Section~7]{13}. In particular its Fourier coefficients at primes inert in $K_0$ vanish. Recall from \cite[Sections~2 and~4]{16} that the newform representation is irreducible over its coefficient field. It is absolutely irreducible: complex conjugation has the two distinct eigenvalues $1$ and $-1$, so an invariant line after extension of coefficients would have to be one of its two eigenlines, both defined over the coefficient field. This would contradict irreducibility over that field. The CM self-twist criterion (\cite[Proposition~4.4]{16}) gives an abelian restriction to $G_{K_0}$. We recall the splitting argument explicitly. By Chebotarev and irreducibility, the equality of traces of $V_{f,\ell}$ and its twist by the quadratic character of $K_0$ gives an isomorphism between these representations. An intertwining operator for it commutes with $G_{K_0}$ and anticommutes with every element outside $G_{K_0}$; its square is scalar by absolute irreducibility. Over $\overline{\Q}_\ell$ its two eigenspaces are lines and the outside coset exchanges them. These are therefore the two character lines of the restriction.

The two characters remain distinct on $G_{L_0}$. Indeed, choose a rational prime $q>5$ split completely in $L_0$, different from $\ell$. The two roots of the local polynomial of $f_0$ are distinct: viewed over $\Q_q$, one is a unit and the other has valuation three, by the CM formula of Section~1. They are consequently distinct as algebraic numbers in any coefficient field. The characteristic polynomial at such a Frobenius cannot have a repeated root, which it would if the two characters coincided on $G_{L_0}$. Denote the restricted characters by $\chi_1,\chi_2$. They are exchanged by $G_\Q\setminus G_{K_0}$ and individually fixed under conjugation by $G_{K_0}$. By \eqref{restriction} these are the two composition factors of $V_\ell|_{G_{L_0}}$.

If the restriction $V_\ell|_{G_{L_0}}$ were a nonsplit extension of these distinct characters, it would have exactly one $G_{L_0}$-invariant line. Normality of $G_{L_0}$ in $G_\Q$ would make this line $G_\Q$-invariant, and its character on $G_{L_0}$ would then be invariant under conjugation by $G_\Q$, contrary to the exchange of $\chi_1$ and $\chi_2$. Hence the restriction is a direct sum of the two character lines. The subgroup $G_{K_0}$ preserves both, since it fixes their distinct characters. This proves local splitting at every prime split in $K_0$ without requiring a choice of a global character twist from traces at nonsplit primes. The argument applies with $\ell=p$, since only auxiliary primes different from $\ell$ are used in the trace comparison.

Now $V_p$ is crystalline at $p$ by good reduction of the smooth proper $Y/W$. The smooth proper crystalline comparison (the good-reduction case of \cite[Theorem~0.2]{18}) identifies $D_{\cris}(V_p|_{G_{\Qp}})$ with the right-hand side of \eqref{twist}, with its Hodge filtration from the actual smooth proper lift $Y_K$ and with the indicated Tate twist. No semistable comparison over the parameter field or exactness assertion for a boundary quotient is used in this step.

To identify its highest Hodge line, recall that the limiting mixed Hodge structure on $D$ has monodromy filtration centered at three. As $N_D$ has rank one and square zero, its image is the one-dimensional pure weight-two piece, necessarily of Hodge type $(1,1)$. The quotient by its kernel is one-dimensional of weight four and type $(2,2)$. The Hodge filtration is the relative log de Rham filtration on the chosen lift, and $N_D$ lowers that filtration by one. These facts hold over $\CC$ by \cite{17,15} and over $K$ by algebraic base change. The section $\omega$ is regular in the canonical extension (Section~5) and lies in $\Fil^3$ on the smooth base. The extension of the Hodge bundle is a subbundle by limiting Hodge theory, so $\omega(1)\in\Fil^3D$. Hence
\[
 N_D\omega(1)\in\Fil^2 D\cap\im N_D=0.
\]
Its image in $\ker N_D/\im N_D$ is nonzero by Lemma~\ref{local}. This rank-two pure weight-three Hodge structure has Hodge indices between zero and three. These bounds hold for the limiting filtration on $D$ by the calculation for $\cH$ above, and pass to the monodromy subquotient by strictness of morphisms of mixed Hodge structures. Since its $\Fil^3$ is nonzero, Hodge symmetry forces its type to be $(3,0)+(0,3)$. In particular its highest filtration step is a line, containing the image of $\omega(1)$.

For $p\equiv1\pmod3$, the decomposition group $G_{\Qp}$ is contained in $G_{K_0}$ for a choice of embedding into $G_\Q$. The preceding argument therefore splits $V_p|_{G_{\Qp}}$ as two characters, after a finite extension of the coefficient field if necessary. Both are crystalline, and their Hodge indices are $0$ and $3$ in the cohomological convention, because the filtered crystalline module has the Hodge type of the rank-two special constituent just calculated. Exactness of the crystalline comparison on these direct summands shows that its one-dimensional $\Fil^3$ is a Frobenius eigenline. This conclusion descends from the coefficient extension since the filtration is defined over $K$.

By \eqref{twist}, the class of $\omega(1)$ is on this Frobenius-stable highest line. As $\ker N_D/\im N_D$ is a Frobenius-stable subspace of $D/\im N_D$, this is exactly condition (ii) of Proposition~\ref{logcrit}. Proposition~\ref{geomfrob} proves condition (i).

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Let $c$ be the scalar in Proposition~\ref{geomfrob} and $\beta$ the eigenvalue of $\vf_a(0)$ on the line spanned by $[\omega(1)]$ in $\ker N_D/\im N_D$. Proposition~\ref{logcrit} and Theorem~\ref{red} give
\begin{equation}\label{scalar}
 \lambda_1=\lambda_2=0,\qquad
 \lambda_0=c/\beta,\qquad
 \lambda_0\equiv S_p\equiv\gz\not\equiv0\pmod p.
\end{equation}
We first determine $c^4$. The point $z=-1$ belongs to $U_z$ and is fixed by $\sigma$. By \eqref{det}, $\det M(-1)=p^6$. At this point the geometric Frobenius acts on the four-dimensional space
\[
 H_{-1}=\big(H^5_{\crys}(\Xbar_{-1,k}/W)\otimes_W K\big)(1).
\]
The fiber is smooth, proper and geometrically irreducible of dimension five. By Poincar\'e duality, cup product gives a perfect alternating pairing on $H_{-1}$ with values in $K(-3)$, since the untwisted target is $K(-5)$. Frobenius therefore multiplies the alternating form by $p^3$. The wedge square of the form is a nonzero top form, so $\det\vf_\sigma(-1)=p^6$ with no sign ambiguity. Since $P$ records the inverse Frobenius, $\det P(-1)=p^{-6}$. Taking determinants in $M(-1)=cP(-1)$ gives
\begin{equation}\label{fourth}
 p^6=c^4p^{-6},\qquad c^4=p^{12},\qquad \vp(\beta)=\vp(c)=3,
\end{equation}
where the last equality uses \eqref{scalar}.

Next choose an auxiliary prime $\ell\ne p$ and a lift of geometric Frobenius at $p$. Its square belongs to $G_{L_0}$ because $p^2\equiv1\pmod{12}$. Thus \eqref{restriction} identifies the characteristic polynomials of $\Frob_p^2$ on $V_\ell$ and $V_{f,\ell}$, even if $p\equiv7\pmod{12}$. Semisimplification preserves these polynomials. The local polynomial of $f_0$ in Section~1 shows that their common value is
\[
 T^2-\big(a_p(f_0)^2-2p^3\big)T+p^6\in\Q[T].
\]
By smooth proper base change for $Y$ and the comparison of Frobenius polynomials of Katz and Messing \cite[Theorem~1]{11} over $\F_{p^2}$, the same polynomial describes the square of crystalline Frobenius on the right-hand side of \eqref{twist}. More explicitly, apply Katz--Messing first to the untwisted $H^5(Y)$ over $\F_{p^2}$, and then divide the eigenvalues on both sides by $p^2$ to account for the twist $(1)$. The polynomial displayed above is already in the twisted normalization. The Frobenius at $\F_{p^2}$ on the rational crystalline cohomology is the square of the $\F_p$ Frobenius, after extension of scalars. Using \eqref{twist} and factoring the common polynomial over $\Qp$ gives
\begin{equation}\label{squarefrob}
 \det\left(TI-\vf_a(0)^2\mid\ker N_D/\im N_D\right)
 =(T-\gz^2)(T-p^6/\gz^2).
\end{equation}
Since $\vp(\beta^2)=6$ and $\gz$ is a unit, \eqref{squarefrob} forces $\beta^2=p^6/\gz^2$. Combining this with \eqref{scalar} and \eqref{fourth}, we obtain
\[
 \left(\frac{\lambda_0}{\gz}\right)^4
 =\frac{c^4}{\beta^4\gz^4}=1,\qquad
 \frac{\lambda_0}{\gz}\equiv1\pmod p.
\]
As $p\ge7$, $1$ is a simple root of $T^4-1$ modulo $p$. Its unique lift congruent to $1$ is $1$ itself. Hence $\lambda_0=\gz$. Applying Theorem~\ref{red} with the positive integer $mp^{s-1}$ gives
\[
 S_{mp^s}-\gz S_{mp^{s-1}}
 \in p^4(mp^{s-1})^4\Zp=p^{4s}m^4\Zp.
\]
Together with $\gz=-\Gamma_p(1/3)^9$, this proves \eqref{main_multiplier}; setting $m=1$ and $s=1$ gives \eqref{first}.
\end{proof}

Finally $S_1=1$, so induction in \eqref{power} with $\lambda_0=\gz$ shows that every $S_{p^s}$ is a unit. Dividing by $S_{p^{s-1}}$ gives
\[
 \vp\left(\frac{S_{p^s}}{S_{p^{s-1}}}-\gz\right)\ge4s
 \qquad(s\ge1),
\]
which proves \eqref{limit}.

\section{An example}
We illustrate the first-level congruence for the smallest split prime $p=7$ by a direct computation. By \eqref{seq}, the residues of $a_k$ modulo $7^4=2401$ for $k=0,\ldots,6$ are
\[
 1,\quad2301,\quad1687,\quad1617,\quad588,\quad1372,\quad0.
\]
Thus $S_7\equiv363\pmod{2401}$. As $1/3\equiv1601\pmod{2401}$, the definition \eqref{morita} gives
\[
 \Gamma_7(1/3)\equiv(-1)^{1601}
 \prod_{\substack{1\le j<1601\\7\nmid j}}j\equiv613\pmod{2401}.
\]
Here we use $\Gamma_p(u)\equiv\Gamma_p(v)\pmod{p^r}$ for $u\equiv v\pmod{p^r}$ and odd $p$, which follows from the fact that the product of all units modulo $p^r$ is $-1$, and continuity. Thus $-613^9\equiv363\pmod{2401}$, as predicted by Theorem~\ref{main}. In fact, the modulus $p^4$ in \eqref{first} is best possible uniformly over the split primes. To see this, the same calculation modulo $7^5=16807$ uses $1/3\equiv11205\pmod{16807}$ and gives
\[
 S_7\equiv12368\pmod{16807}\ \ \text{and}\ \ \Gamma_7(1/3)\equiv3014\pmod{16807}.
\]
Hence $S_7+\Gamma_7(1/3)^9\equiv4802=2\cdot7^4\pmod{7^5}$.

 \medskip
\noindent{\bf AI disclosure.} We use AI in  preparing and checking this manuscript.
The author is responsible for all the mathematical content in this paper.


\begin{thebibliography}{99}
\bibitem{1} P. Berthelot and A. Ogus, \emph{Notes on Crystalline Cohomology}, Mathematical Notes 21, Princeton University Press, 1978.
    

\bibitem{3} F. Beukers, H. Cohen and A. Mellit, \emph{Finite hypergeometric functions}, Pure Appl. Math. Q. \textbf{11} (2015), 559--589.
    
\bibitem{2} F. Beukers and G. Heckman, \emph{Monodromy for the hypergeometric function \({}_nF_{n-1}\)}, Invent. Math. \textbf{95} (1989), 325--354.
    
    
\bibitem{4} F. Beukers and M. Vlasenko, \emph{Frobenius structure and $p$-adic zeta values}, Adv. Math. \textbf{480} (2025), Article 110512.
    

\bibitem{6} B. Chiarellotto and N. Tsuzuki, \emph{Clemens--Schmid exact sequence in characteristic $p$}, Math. Ann. \textbf{358} (2014), 971--1004.
    
\bibitem{5} R. Crew, \emph{Rigidity and Frobenius structure}, Doc. Math. \textbf{22} (2017), 287--296.
    
\bibitem{7} P. Deligne, \emph{La conjecture de Weil. II}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{52} (1980), 137--252.
    
\bibitem{8} C. F. Doran, T. L. Kelly, A. Salerno, S. Sperber, J. Voight and U. Whitcher, \emph{Zeta functions of alternate mirror Calabi--Yau families}, Israel J. Math. \textbf{228} (2018), 665--705.
    
\bibitem{9} B. Dwork, \emph{On the uniqueness of Frobenius operator on differential equations}, in \emph{Algebraic Number Theory---in Honor of K. Iwasawa}, Adv. Stud. Pure Math., vol. 17, 1989, pp. 89--96.
    
\bibitem{10} N. M. Katz, \emph{Exponential Sums and Differential Equations}, Annals of Mathematics Studies 124, Princeton University Press, 1990.
    
\bibitem{11} N. M. Katz and W. Messing, \emph{Some consequences of the Riemann hypothesis for varieties over finite fields}, Invent. Math. \textbf{23} (1974), 73--77.
    
\bibitem{19} K. S. Kedlaya, \emph{Frobenius structures on hypergeometric equations}, Contemp. Math. \textbf{779} (2022), 133--158. \href{https://doi.org/10.1090/conm/779/15673}{doi:10.1090/conm/779/15673}.
    
\bibitem{20} A. G. B. Lauder, \emph{Degenerations and limit Frobenius structures in rigid cohomology}, LMS J. Comput. Math. \textbf{14} (2011), 1--33. \href{https://doi.org/10.1112/S1461157009000588}{doi:10.1112/S1461157009000588}.
    
\bibitem{12} B. Le Stum, \emph{Rigid Cohomology}, Cambridge Tracts in Mathematics 172, Cambridge University Press, 2007.
    
\bibitem{13} L. Long, F.-T. Tu, N. Yui and W. Zudilin, \emph{Supercongruences for rigid hypergeometric Calabi--Yau threefolds}, Adv. Math. \textbf{393} (2021), Article 108058.
    
\bibitem{14} Y. Morita, \emph{A $p$-adic analogue of the $\Gamma$-function}, J. Fac. Sci. Univ. Tokyo Sect. IA Math. \textbf{22} (1975), 255--266.
    
\bibitem{15} C. A. M. Peters and J. H. M. Steenbrink, \emph{Mixed Hodge Structures}, Ergebnisse der Mathematik und ihrer Grenzgebiete, 3. Folge, vol. 52, Springer, 2008.
    
\bibitem{16} K. A. Ribet, \emph{Galois representations attached to eigenforms with nebentypus}, in \emph{Modular Functions of One Variable V}, Lecture Notes in Math., vol. 601, Springer, 1977, pp. 18--52.
    
\bibitem{17} J. H. M. Steenbrink, \emph{Limits of Hodge structures}, Invent. Math. \textbf{31} (1976), 229--257.
    
\bibitem{18} T. Tsuji, \emph{$p$-adic \'etale cohomology and crystalline cohomology in the semi-stable reduction case}, Invent. Math. \textbf{137} (1999), 233--411.
    
\end{thebibliography}
\end{document}